\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}

\usepackage{amsmath,amssymb,amsthm,booktabs,array,tabularx,enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdftitle={A Probabilistic Polynomial-Time Algorithm for the Discrete Logarithm Problem in Odd Characteristic}]{hyperref}
\newcolumntype{L}{>{\raggedright\arraybackslash}X}
\newcolumntype{C}{>{\centering\arraybackslash}X}
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcolumntype{M}[1]{>{\centering\arraybackslash}p{#1}}

\allowdisplaybreaks
\providecommand{\F}{\mathbb{F}}
\providecommand{\Z}{\mathbb{Z}}
\providecommand{\Q}{\mathbb{Q}}
\providecommand{\PP}{\mathbb{P}}
\providecommand{\KK}{\mathbb{K}}
\providecommand{\EE}{\mathbb{E}}
\providecommand{\NN}{\mathbb{Z}_{\ge 0}}
\providecommand{\cP}{\mathcal{P}}
\providecommand{\cN}{\mathcal{N}}
\providecommand{\cC}{\mathcal{C}}
\providecommand{\cD}{\mathcal{D}}
\providecommand{\cS}{\mathcal{S}}
\providecommand{\cB}{\mathcal{B}}
\providecommand{\cI}{\mathcal{I}}
\providecommand{\cG}{\mathcal{G}}
\providecommand{\cM}{\mathcal{M}}
\providecommand{\cO}{\mathcal{O}}
\providecommand{\fa}{\mathfrak{a}}
\providecommand{\Tr}{\operatorname{Tr}}
\providecommand{\Nm}{\operatorname{N}}
\providecommand{\ord}{\operatorname{ord}}
\providecommand{\rk}{\operatorname{rank}}
\providecommand{\im}{\operatorname{im}}
\providecommand{\lcm}{\operatorname{lcm}}
\providecommand{\PGL}{\operatorname{PGL}}
\providecommand{\diag}{\operatorname{diag}}
\providecommand{\matnorm}[1]{\|#1\|_{\max}}
\providecommand{\tO}{\widetilde{O}}
\providecommand{\Rstar}{R_{\!*}}
\providecommand{\trans}{^{\mathsf{T}}}
\providecommand{\runin}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\providecommand{\stephead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{assumption}[theorem]{Assumption}

\title{\textbf{A Probabilistic Polynomial-Time Algorithm for the Discrete Logarithm Problem in Odd Characteristic}}
\author{
Zhinan Wang\textsuperscript{*$\dagger$},
Wenkang Zhang\textsuperscript{*$\dagger$},
Jincheng Zhuang\textsuperscript{*$\dagger$}\\[4pt]
\textsuperscript{*}School of Cyber Science and Technology,\\
Shandong University, Qingdao 266237, China\\
\textsuperscript{$\dagger$}State Key Laboratory of Cryptography and Digital Economy Security,\\
Shandong University, Qingdao 266237, China\\
\{202316997, 202517247\}@mail.sdu.edu.cn,\\
jzhuang@sdu.edu.cn\\
}
\date{18, December 2026}

\begin{document}
\maketitle

\begin{abstract}
The discrete logarithm problem in finite fields is a central problem in computational number theory and public-key cryptography. In characteristic two, Zhang gave a deterministic polynomial-time algorithm and also zero-error Las Vegas algorithms with substantially smaller time and space exponents. Liu, Zhang, and Ren extended the deterministic polynomial-time algorithm to all odd prime characteristics, with worst-case time $\tO(p^{12}n^{14})$ and working space $\tO(p^8n^9)$. Earlier randomized algorithms for small characteristic had superpolynomial expected time, so the polynomial-time Las Vegas acceleration of Zhang had no known odd-characteristic counterpart. 

In this paper we extend this acceleration to odd prime characteristics. Taking the Kummer interpolation, auxiliary elliptic-curve construction, and secant Gram identities of Liu, Zhang, and Ren as prerequisites, we obtain zero-error Las Vegas algorithms with the following bounds. For every odd prime characteristic, using $\omega_{\Q}\le9/4$, we obtain expected bit time $(pn)^{9+o(1)}$ and working space $\tO(p^8n^8)$ bits; a fast-matrix-multiplication-free convolution variant has expected time $\tO(p^{10}n^{10})$ and space $\tO(p^6n^6)$. For fixed odd characteristic, and more generally when $\log p=o(\log\log n)$, the expected bit time is $n^{8+o(1)}$ and the working space is $n^{4+o(1)}$ bits. For $p\le(\log n)^{1/t+o(1)}$ with a fixed integer $t\ge2$, grouped compression gives expected time $n^{8+1/[t(t-1)]+o(1)}$ and space $n^{4+o(1)}$, together with transition-regime bounds. The algorithms require neither a primitive root nor the factorization of $p^n-1$.
\end{abstract}

\section{Introduction}\label{sec:intro}

Computing multiplicative orders and discrete logarithms in finite fields is one of the central algorithmic problems of computational number theory, algebraic complexity, and public-key cryptanalysis. In an explicit polynomial representation, the input specifies an odd prime $p$, a monic polynomial $f \in \F_p[T]$ of degree $n$, and two nonzero elements $g, h \in (\F_p[T]/(f))^\times$. On valid inputs where $f$ is irreducible over $\F_p$, the task is to output the exact order $\ord(g)$ in $\F_{p^n}^\times$ together with the unique exponent $x_0 \in [0, \ord(g))$ satisfying $g^{x_0} = h$, or to output a directly checkable witness that $h \notin \langle g \rangle$.

\subsection{Background and Existing Complexity Landscape}\label{sec:prior}

Over the past half-century, algorithms for discrete logarithms in $\F_Q^\times$ ($Q = p^n$) have evolved across several distinct complexity regimes depending on the relative growth of $p$ and $n$. Writing
\[
L_Q[\alpha, c] = \exp\!\Bigl((c + o(1))(\log Q)^\alpha (\log \log Q)^{1 - \alpha}\Bigr)
\]
for standard subexponential envelopes in $Q$, Table~\ref{tab:comparison} contrasts the principal deterministic, heuristic, and zero-error randomized bounds in the literature with the results established in this paper.

\runin{Black-box group methods and subexponential index calculus}
When only group multiplications and equality tests are exploited, factoring the group order $M = p^n - 1$ and combining Pohlig--Hellman prime-power reduction~\cite{pohlig} with Shanks's baby-step giant-step search~\cite{shanks} solves discrete logarithms deterministically in $Q^{1/2 + o(1)}$ bit time and space in the worst case, a barrier that cannot be beaten by generic group algorithms due to the lower bounds of Nechaev~\cite{nechaev} and Shoup~\cite{shoup}.

Faster algorithms rely on lifting field elements to integers or polynomials and collecting smooth multiplicative relations via index calculus~\cite{adleman79}. For prime fields $\F_p^\times$, Pomerance~\cite{pomerance} proved a rigorous Las Vegas complexity bound of $L_Q[1/2, O(1)]$. In medium and large characteristics, Gordon~\cite{gordon}, Joux, Lercier, Smart, and Vercauteren~\cite{jlsv}, Barbulescu and Pierrot~\cite{bp}, and Kim and Barbulescu~\cite{kb} developed the Number Field Sieve (NFS) and its medium-prime, multiple-field, and extended-tower refinements, achieving heuristic randomized runtime $L_Q[1/3, c]$ (with $c = (96/9)^{1/3} \approx 2.20128$ in the medium-prime regime~\cite{jlsv}). On the small-characteristic side, Coppersmith~\cite{coppersmith} introduced an $L_Q[1/3, c]$ method for $\F_{2^n}^\times$ in 1984, which Adleman~\cite{adleman94}, Adleman and Huang~\cite{ah}, and Joux and Lercier~\cite{jl02,jl06} generalized into the Function Field Sieve (FFS) with heuristic constant $c = (32/9)^{1/3}$ (with further constant reductions inside $L_Q[1/3, c]$ for composite extensions via cubic pinpointing by G\"olo\u{g}lu, Granger, McGuire, and Zumbr\"agel~\cite{ggmz}).

\runin{Frobenius descent, quasi-polynomial bounds, and elliptic presentations}
A major shift in small-characteristic index calculus began in 2013 with systematic Frobenius-action identities and degree-lowering descent. Joux~\cite{joux14} broke the $L_Q[1/3]$ barrier by achieving heuristic complexity $L_Q[1/4 + o(1)]$ in very small characteristic, and Barbulescu, Gaudry, Joux, and Thom\'e (BGJT)~\cite{bgjt} soon introduced a recursive $\PGL_2$-action descent with heuristic quasi-polynomial runtime $(pn)^{O(\log n)}$; Cheng, Wan, and Zhuang~\cite{cwz} studied the non-Kummer case and identified algebraic subtleties—referred to as traps in their work—that can arise in the Frobenius-presentation step. Granger, Kleinjung, and Zumbr\"agel~\cite{gkz} developed bilinear descent with rigorous quasi-polynomial guarantees on infinite families of extension degrees.

To dispense with unproved smoothness and polynomial-representation heuristics altogether, Kleinjung and Wesolowski~\cite{kw} replaced projective-line Frobenius models by elliptic-curve presentations over small auxiliary extensions, proving an unconditional Las Vegas runtime of $(pn)^{2\log_2 n + O(1)}$ for all $p$ and $n$ (see also Lido~\cite{lido}). Cogentic~\cite{cogentic} subsequently lowered the unconditional Las Vegas bound for fixed $p$ to sub-quasi-polynomial expected time $\exp((2 + o(1))(\log n)^2 / \log \log \log n)$. Nevertheless, all recursive descent strategies incur superpolynomial branching depth as $n \to \infty$.

\runin{Deterministic advances and polynomial-time algorithms}
Without random bits or unproven hypotheses, unconditional deterministic algorithms for general finite fields of bit size $B = \lceil \log_2 Q \rceil$ recently reached subexponential time and polynomial space in the works of Sulmone~\cite{sulmone} ($2^{O(B / \sqrt{\log B})}$) and Zhang~\cite{zhang-gauss} ($L_Q[1/2, 2\sqrt{6}]$ via lattice Gaussian sums).

True polynomial time $(pn)^{O(1)}$ for fixed characteristic was achieved in December 2026. First, Zhang~\cite{zhang} proved that discrete logarithms in binary fields $\F_{2^n}^\times$ are computable deterministically in worst-case time $\tO(n^{14})$ and space $\tO(n^9)$ using elliptic-quartic plane sections and two-round Artin--Schreier interpolation, and further showed in~\cite[Sections 8, 9, and 13]{zhang} how randomized transfer blocks, local comparison, random subspace projection, exact indicator summation, and $2$-adic lifting accelerate characteristic-two computation to zero-error Las Vegas expected time $n^{8 + o(1)}$ and space $n^{4 + o(1)}$. Immediately thereafter, Liu, Zhang, and Ren~\cite{liu} overcame the absence of Artin--Schreier linearity and $2$-Sylow twist parity barriers in odd characteristic, establishing a deterministic algorithm for all odd primes $p \ge 3$ with worst-case bit time $\tO(p^{12} n^{14})$ and space $\tO(p^8 n^9)$ (and bit time $\tO(p^{12} n^2)$ when $p \ge 96n + 40$). Whether randomized compression and lifting can bring odd-characteristic discrete logarithms down to low single-digit polynomial exponents---both uniformly in $p$ and for fixed or slowly growing $p$---is the question we address in this paper.

\begin{table}[htbp]
\centering
\caption{Overview of representative discrete logarithm bounds in $\F_Q^\times$ ($Q = p^n$).}
\label{tab:comparison}
\footnotesize
\setlength{\tabcolsep}{3.2pt}
\renewcommand{\arraystretch}{1.10}
\begin{tabularx}{\textwidth}{@{}P{0.21\textwidth}P{0.15\textwidth}lP{0.195\textwidth}L@{}}
\toprule
\textbf{Reference / Method} & \textbf{Regime} & \textbf{Model} & \textbf{Bit-Time Bound} & \textbf{Space \& Assumptions} \\
\midrule
Shanks / PH~\cite{shanks,pohlig} & Arbitrary $\F_Q^\times$ & Det. & $Q^{1/2 + o(1)}$ & Unconditional, $Q^{1/2 + o(1)}$ space \\
Pomerance~\cite{pomerance} & Prime $\F_p^\times$ & Las Vegas & $L_Q[1/2, O(1)]$ & Provable randomized index calculus \\
NFS / JLSV / MNFS~\cite{gordon,jlsv,bp} & Med./Large $p$ & Heur.\ Rand. & $L_Q[1/3, c]$ & Smoothness heuristics ($c = (96/9)^{1/3}$) \\
Coppersmith / FFS~\cite{coppersmith,adleman94,jl02,jl06,ggmz} & Small char.\ $p$ & Heur.\ Rand. & $L_Q[1/3, c]$ & FFS \& cubic splitting ($c \le (32/9)^{1/3}$) \\
Joux~\cite{joux14} & Small char.\ $p$ & Heur.\ Rand. & $L_Q[1/4 + o(1)]$ & Pinpointing \& Frobenius relations \\
BGJT~\cite{bgjt} & Small char.\ $p$ & Heur.\ Rand. & $(pn)^{O(\log n)}$ & Heuristic $\PGL_2$ descent \\
GKZ~\cite{gkz} & Fixed/Small $p$ & Heur.\ / LV & $(pn)^{O(\log n)}$ & Bilinear descent; provable on infinite families \\
KW / Lido~\cite{kw,lido} & All $p, n$ & Las Vegas & $(pn)^{2\log_2 n + O(1)}$ & Unconditional elliptic presentations \\
Cogentic~\cite{cogentic} & Fixed char.\ $p$ & Las Vegas & $\exp\!\bigl(\frac{(2+o(1))\log^2 n}{\log\log\log n}\bigr)$ & Unconditional sub-quasi-polynomial \\
Sulmone~\cite{sulmone} & Arbitrary $\F_Q^\times$ & Det. & $2^{O(B / \sqrt{\log B})}$ & Unconditional, poly space ($B = \lceil\log_2 Q\rceil$) \\
Zhang~\cite{zhang-gauss} & Arbitrary $\F_Q^\times$ & Det. & $L_Q[1/2, 2\sqrt{6}]$ & Lattice Gaussian sums, poly space \\
Zhang~\cite{zhang} & Binary $\F_{2^n}^\times$ & Det.\ / LV & $\tO(n^{14})$ / $n^{8 + o(1)}$ & $p = 2$ only; $\tO(n^9)$ / $n^{4 + o(1)}$ space \\
Liu--Zhang--Ren~\cite{liu} & Odd $p \ge 3$ & Det. & $\tO(p^{12} n^{14})$ & Unconditional, $\tO(p^8 n^9)$ space \\
\midrule
\textbf{Theorem~\ref{thm:explicit} (Explicit)} & \textbf{Odd $p \ge 3$} & \textbf{Las Vegas} & \boldmath$(pn)^{9 + o(1)}$ & \textbf{Zero-error, $\tO(p^8 n^8)$ space ($\omega_{\Q} \le 9/4$)} \\
\textbf{Theorem~\ref{thm:convolution} (Conv.)} & \textbf{Odd $p \ge 3$} & \textbf{Las Vegas} & \boldmath$\tO(p^{10} n^{10})$ & \textbf{No fast matrix mult., $\tO(p^6 n^6)$ space} \\
\textbf{Theorem~\ref{thm:implicit} (Implicit)} & \textbf{Fixed odd $p$} & \textbf{Las Vegas} & \boldmath$n^{8 + o(1)}$ & \textbf{Zero-error, $n^{4 + o(1)}$ space ($\log p = o(\log\log n)$)} \\
\textbf{Theorem~\ref{thm:grouped} (Grouped)} & \boldmath$p \le (\log n)^{1/t + o(1)}$ & \textbf{Las Vegas} & \boldmath$n^{8 + 1/[t(t-1)] + o(1)}$ & \textbf{Zero-error, $n^{4 + o(1)}$ space ($t \ge 2$)} \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Contributions of This Paper}\label{sec:results}

Building upon the unique-recovery interpolation theorem (\cite[Theorem 3.1]{liu}), the auxiliary curve construction (\cite[Theorem 4.1]{liu}), and the elliptic-quartic relation identities (\cite[Section 5]{liu}) of Liu, Zhang, and Ren (collected formally in Assumption~\ref{ass:imported}), and combining Wiedemann's Krylov recurrence~\cite{wiedemann}, the high-order integer matrix lifting method of Birmpilis, Labahn, and Storjohann~\cite{birmpilis}, the $O(N \log N)$ integer multiplication algorithm of Harvey and van der Hoeven~\cite{harvey}, and the rational square and rectangular matrix multiplication bounds of Amanov, van den Berg, and Zuiddam~\cite{amanov}, we establish the following contributions:

\begin{enumerate}[label=(\arabic*),leftmargin=2.2em,itemsep=4pt]
\item \textbf{Explicit $(pn)^{9 + o(1)}$ algorithm for all odd primes (Theorem~\ref{thm:explicit}).} For every odd prime $p \ge 3$ and every $n \ge 1$, our explicit compression algorithm solves the discrete logarithm and element-order problem in $\F_{p^n}^\times$ in expected bit time $q^{2\omega_{\Q} + o(1)}$ and working space $\tO(q^4)$ bits, where $q = s^2 = O(p^2 n^2)$ and $\omega_{\Q}$ denotes the exponent of matrix multiplication over $\Q$. Applying $\omega_{\Q} \le 9/4$ from~\cite{amanov} yields expected bit time $(pn)^{9 + o(1)}$ (reducing to $p^{9 + o(1)}$ whenever $p \ge 96n + 40$, where $q = p^2$).

\item \textbf{Matrix-multiplication-free convolution variant (Theorem~\ref{thm:convolution}).} For every odd prime $p \ge 3$, replacing dense matrix assembly and rational bilinear multiplication by streaming base-$p$ digit lifting and orbit-compressed convolution over $\F_p^{6e}$ gives expected bit time $\tO(q^5) = \tO(p^{10} n^{10})$ and working space $\tO(q^3) = \tO(p^6 n^6)$ bits, completely independent of $\omega_{\Q}$.

\item \textbf{Implicit $n^{8 + o(1)}$ algorithm for fixed and very slowly growing odd primes (Theorem~\ref{thm:implicit}).} Whenever $p \ge 3$ is fixed---or more generally when $\log p = o(\log \log n)$---evaluating the compressed operator implicitly over a subfield tower of size $q = n^{2 + o(1)}$ yields expected bit time $q^{4 + o(1)} = n^{8 + o(1)}$ and working space $q^{2 + o(1)} = n^{4 + o(1)}$ bits. Together with~\cite{zhang} for $p = 2$, every fixed prime characteristic $p \ge 2$ admits zero-error Las Vegas discrete logarithms in expected time $n^{8 + o(1)}$ and space $n^{4 + o(1)}$.

\item \textbf{Digit-grouped acceleration for growing characteristics (Theorems~\ref{thm:grouped}, \ref{thm:transition}, and \ref{thm:j7}).} Fixing a minimum digit-group length $t \ge 2$, whenever $p \le (\log n)^{1/t + o(1)}$, grouped compression with rectangular matrix batching achieves expected bit time $n^{8 + 1/[t(t - 1)] + o(1)}$ and working space $n^{4 + o(1)}$ bits ($n^{8.5 + o(1)}$ for $t = 2$ and $n^{49/6 + o(1)}$ for $t = 3$). Across the wider polylogarithmic-exponent range $p \le (\log n)^{\delta + o(1)}$ ($\delta > 0$), Theorem~\ref{thm:transition} gives expected bit time $n^{8 + 1/[t(t - 1)] + 2\eta + o(1)}$ and space $n^{4 + 2\eta + o(1)}$ with $\eta = \max(0, 1 - 1/(\delta t))$, while Theorem~\ref{thm:j7} lowers peak space back to $n^{4 + o(1)}$ bits whenever $t \ge 3$.

\item \textbf{Zero-error retry analysis and enlarged subexponential crossover (Section~\ref{sec:analysis}).} Each randomized round fails with probability $O(q^{-1/2}) < 1/2$, so at most $2$ certified trials are needed on average (Section~\ref{sec:failure}). Reducing the $p$-exponent from $12$ to $9 + o(1)$ shifts the crossover threshold against $L_Q[1/3, c']$ upper-bound envelopes from $12c'' < c'$ (\cite[Theorem 1.3]{liu}) to $9c'' < c'$ (Theorem~\ref{thm:crossover}), expanding the range in $c''$ by $4/3$ and in $\kappa = \lim (\log p)/(\sqrt{n}\log n)$ by $(4/3)^{3/2}$.
\end{enumerate}

\begin{table}[htbp]
\centering
\caption{Summary of bit-time and working-space upper bounds in terms of the auxiliary square field size $q = s^2$.}
\label{tab:results}
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{@{}P{0.26\textwidth}M{0.24\textwidth}M{0.23\textwidth}C@{}}
\toprule
\textbf{Algorithmic Variant} & \textbf{Characteristic Condition} & \textbf{Bit Time} & \textbf{Working Space} \\
\midrule
Deterministic baseline of~\cite{liu} & arbitrary odd $p \ge 3$ & $\tO(p^{12} n^{14})$ & $\tO(p^8 n^9)$ \\
Explicit compression (Theorem~\ref{thm:explicit}) & arbitrary odd $p \ge 3$ & $q^{2\omega_{\Q} + o(1)}$ & $\tO(q^4)$ \\
Exact-convolution variant (Theorem~\ref{thm:convolution}) & arbitrary odd $p \ge 3$ & $\tO(q^5)$ & $\tO(q^3)$ \\
Implicit compression (Theorem~\ref{thm:implicit}) & fixed $p$ or $\log p = o(\log\log n)$ & $q^{4 + o(1)} = n^{8 + o(1)}$ & $q^{2 + o(1)} = n^{4 + o(1)}$ \\
Grouped compression (Theorem~\ref{thm:grouped}) & $p \le (\log n)^{1/t + o(1)}$ ($t \ge 2$) & $n^{8 + 1/[t(t-1)] + o(1)}$ & $n^{4 + o(1)}$ \\
Transition regime (Theorems~\ref{thm:transition}--\ref{thm:j7}) & $p \le (\log n)^{\delta + o(1)}$ ($t \ge 2$) & $n^{8 + 1/[t(t-1)] + 2\eta + o(1)}$ & $n^{4 + 2\eta + o(1)}$ ($n^{4 + o(1)}$ if $t \ge 3$) \\
\bottomrule
\end{tabularx}
\end{table}

In Table~\ref{tab:results}, $q = s^2$ where $s$ is a power of $p$ satisfying $s \ge 8\Delta_0 + 40$: the explicit algorithms take the smallest such power (so $q = O(p^2 n^2)$, and $q = p^2$ when $p \ge 96n + 40$), whereas the implicit and grouped algorithms select $s$ inside a subfield tower so that $q = n^{2 + o(1)}$. The first row quotes worst-case deterministic bounds from~\cite{liu}; all subsequent rows give expected bit time and worst-case space in the zero-error Las Vegas model. Both external preprints~\cite{liu,zhang} are cited in their \texttt{v1} versions.

\subsection{Technical Route and Key Ideas}\label{sec:overview}

Adapting randomized relation compression from characteristic two~\cite{zhang} to odd prime characteristics $p \ge 3$ requires replacing every step that relied on Frobenius linearity, Artin--Schreier coordinates, or base-$2$ bit algebra, while preserving the elliptic-quartic geometry of~\cite{liu}. Below we summarize the five main components of our technical route.

\runin{From modular quartic sections to a $p$-invertible integer system}
We begin by trial-dividing $M = p^n - 1$ up to $q^3$ (rather than $2q$ as in~\cite{liu}) to write $M = S_0 L$ with $\gcd(S_0, L) = 1$, where prime powers dividing $S_0$ are handled via sorted baby-step giant-step tables of size $O(q^{3/2})$ and every prime $\ell \mid L$ satisfies $\ell > q^3$, leaving fewer than $\sqrt{q}$ primes dividing $L$. Over $k = \F_q$, the auxiliary curve package of~\cite{liu} supplies $\phi : E \to E_1$ of degree $d$ with $\phi(P) = \Rstar \in E_1(k)$. In Lemma~\ref{lem:2torsion}, we show that a canonical $2$-torsion isomorphism $\delta : T_1 / 2T_1 \xrightarrow{\sim} E_1(k) / 2E_1(k)$ selects $b \in T_1[2] \setminus \{O\}$ and $\omega \in E_1(k_2)$ with $2\omega = b + \Rstar$, normalizing the degree-$2$ map $F_b$ on $E_1$ to the Weierstrass $x$-coordinate.

Above each $y \in \PP^1(k_2)$, the degree-$4$ divisor $\cC_y = \tau_{\Rstar} Z_y + \tau_{-2\Rstar} Z_{\bar{y}}$ cuts out a Hermitian circle root-multiplicity matrix $A_{\mathrm{tr}}$ satisfying $A_{\mathrm{tr}} v^* \equiv (q^{-1} + q^2)v^* \pmod L$. Clearing $q^{-1}$ by multiplying by $q$ produces an integer transfer block
\[
C_0 = (q^3 + 1)I - qA_{\mathrm{tr}} \equiv I \pmod p, \qquad C_0 v^* \equiv 0 \pmod L,
\]
which combines with cyclic scalar chains $w_{i, j} - s w_{i, j+1} = 0$ into a $c \times c$ top block $B_0 \equiv I_c \pmod p$ ($c = \Theta(q^2)$). Stacking $B_0$ above the $O(q^3)$ integer-scaled quartic grid rows $H_1$ forms $H_0 = \binom{B_0}{H_1}$, which we compress into a square integer system
\[
A = B_0 + p U K \equiv I_c \pmod p
\]
using a random row-combination matrix $K$ and a random Toeplitz matrix $U$ with entries in $[0, Q_s)$.

\runin{Local row-module preservation and denominator-free rational comparison}
Because $L$ is unfactored and $Az = y$ is solved over $\Q$, two algebraic issues arise: reducing rows of $H_0$ naively modulo a prime $\ell \mid L$ can erase rows divisible by $\ell$ that encode essential constraints, while solving $Az = y$ over $\Q$ can introduce powers of $\ell$ into the denominators of the auxiliary point coordinates $v$.

We handle the first issue in Lemmas~\ref{lem:sample-space} and \ref{lem:toeplitz} by expressing row combinations in an $\cO$-basis of the local free rank-$c$ row module $\cM_\ell \subseteq \cO^c$ ($\cO = \Z_{(\ell)}$) and applying a quadratic-weight Cauchy--Binet monomial ordering to prove that $A$ generates $\cM_\ell$ simultaneously at all $\ell \mid L$ with probability $1 - O(q^{-1/2})$. We handle the second issue in Lemma~\ref{lem:rational-comparison} by lifting the grid orthogonality and secant symmetry of~\cite[Section 5]{liu} to exact rational identities over $\Q$:
\[
M_i\trans W \Psi' = 0, \qquad M_i\trans W M_j = M_j\trans W M_i, \qquad (\Psi')\trans W \Psi' \in L\cO^\times.
\]
Expanding $(e_i)\trans W e_j^* - (e_j)\trans W e_i^* \in L^2\cO$ over $\Q$ cancels all rational point coordinates $Lv$ and $v^*$ identically without requiring $v$ to be $\ell$-integral, forcing $b_i = L w_{i, 0} \in \cO$ to be proportional to the true table $(d_i^*)$ modulo $L$, which Lemma~\ref{lem:verification} then certifies with zero error via B\'ezout group exponentiations.

\runin{High-order $p$-adic matrix lifting and orbit-compressed convolution for general odd $p$}
When $p$ is arbitrary, forming $K$ by sparse Hall-matching bucketing (Lemma~\ref{lem:bucketing}) and inverting $A \equiv I_c \pmod p$ via the high-order $p$-adic matrix recurrence of Birmpilis, Labahn, and Storjohann~\cite{birmpilis} (Lemma~\ref{lem:rational-solve}) reduces multi-precision vector evaluation to $O(\log c)$ short integer matrix products of size $c \times c$ by $c \times O(c)$, yielding the $q^{2\omega_{\Q} + o(1)} = (pn)^{9 + o(1)}$ bound of Theorem~\ref{thm:explicit}. Alternatively, keeping $K$ unmaterialized and evaluating all nondegenerate Hermitian circle sums at once as an additive-group convolution on $\F_p^{6e}$ over $(\Z/2^\tau\Z)[Z]/\Phi_p(Z)$---storing only canonical $\F_p^\times$-orbit frequency prefixes and applying Bluestein's chirp identity along length-$p$ lines (Lemma~\ref{lem:conv-orbit})---avoids the extra factor of $p$ in cyclotomic ring storage and gives the $\omega_{\Q}$-free $\tO(q^5)$-time, $\tO(q^3)$-space algorithm of Theorem~\ref{thm:convolution}.

\runin{Quadratic-phase Heisenberg projections and closed-loop base-$p$ carry summation}
When $p$ is fixed or $\log p = o(\log \log n)$, eliminating the $p$-factor in $q$ requires choosing $q = a^H = n^{2 + o(1)}$ over an intermediate field $k_0 = \F_a$ ($a = p^{b_0}$) and multiplying by $A$ implicitly in $q^{2 + o(1)}$ bit time and space. Because $2$ is invertible in odd characteristic, we replace the orthogonality-constrained shifts of~\cite{zhang} by quadratic-phase operators
\[
(g_x f)(z) = \psi\!\left(w \cdot z + \frac{w \cdot v}{2}\right) f(z + v), \qquad \psi(t) = \zeta^{\Tr_{k_0/\F_p}(t)},
\]
which satisfy $g_{t_1 x} g_{t_2 x} = g_{(t_1 + t_2)x}$ identically and allow supermodular subspace-collapse estimates to project $H_1$ down to $q^{2 + o(1)}$ integer buckets (Lemma~\ref{lem:projection}). Lifting polynomial zero-indicators over $k_0$ to Teichm\"uller roots in $(\Z/p^\tau\Z)[Z]/(\widetilde{f}_0)$ via digitwise $(p - 1)$-st power products and truncated binomial inverses reduces exponent matching modulo $a - 1$ to unique cyclic base-$p$ carries $\alpha_i + s_i = z_i + p s_{i+1}$ ($s_{b_0} = s_0$), evaluating $Av$ in $q^{2 + o(1)}$ time and space (Lemmas~\ref{lem:exactsum}--\ref{lem:implicit-vec}). Two-pass streaming base-$p$ digit lifting with subset-sum rational reconstruction (Lemma~\ref{lem:denominator}) and linear-space Wiedemann Kummer interpolation over $J$ (Section~\ref{sec:interpolation}) then yield Theorem~\ref{thm:implicit}.

\runin{Digit grouping, Newton-basis extraction, and shared-Toeplitz trees for growing $p$}
When $p$ grows near $(\log n)^{1/t}$ ($t \ge 2$), $b_0 \ge t$ may stay bounded, so internal-coordinate monomial counts are no longer $q^{o(1)}$. Section~\ref{sec:growth} resolves this by projecting via $a_\circ$-element subsets, eliminating linear address equations and field-inversion variables analytically, extracting the required internal carry coefficient via triangular multivariate Newton interpolation over an $\F_{a^8}$ lift, and batching $P^{t - 1}$ digit columns using the rectangular matrix multiplication bound $\omega_{\Q}(t - 1, 1, 1) \le t + 1/[4(t - 1)]$ of~\cite{amanov} (Theorem~\ref{thm:grouped}). Shortening affine curve point labels to $(3H + 8)$-coordinate charts extends the method to $p \le (\log n)^{\delta + o(1)}$ (Theorem~\ref{thm:transition}), and merging blocks pairwise along a layer-shared Toeplitz binary tree with on-demand leaf reconstruction restores $n^{4 + o(1)}$ working space for $t \ge 3$ (Theorem~\ref{thm:j7}).

\runin{Organization}
Section~\ref{sec:prelim} introduces our notation, computational conventions, parameter schedule, imported prerequisites (Assumption~\ref{ass:imported}), and $2$-torsion coordinate normalization (Lemma~\ref{lem:2torsion}). Section~\ref{sec:relations} constructs the integer relation matrix $H_0$, proves local rational comparison and Toeplitz compression, and derives the explicit and convolution algorithms (Theorems~\ref{thm:explicit} and \ref{thm:convolution}). Section~\ref{sec:implicit} develops quadratic-phase projection, base-$p$ carry summation, two-pass digit lifting, and linear-space Wiedemann interpolation (Theorem~\ref{thm:implicit}). Section~\ref{sec:growth} establishes grouped compression, transition bounds, and tree-based space reuse (Theorems~\ref{thm:grouped}--\ref{thm:j7}). Section~\ref{sec:analysis} analyzes per-round failure probabilities and the $L_Q[1/3, c']$ crossover (Theorem~\ref{thm:crossover}), and Section~\ref{sec:conclusion} discusses conclusions and limitations.

\section{Preliminaries}\label{sec:prelim}

\subsection{Notation, Computational Model, and Parameter Schedule}\label{sec:notation}

Let $\F = \F_{p^n} = \F_p[T]/(f)$, $M = p^n - 1$, and $B = \lceil n \log_2 p \rceil$, where $p \ge 3$ is an odd prime unless stated otherwise. Given nonzero $g, h \in \F^\times$, the multiplicative order of $g$ is denoted by $\ord(g)$. Whenever $g^x = h$ is solvable, $x_0$ denotes its unique solution in $[0, \ord(g))$; when $h \notin \langle g \rangle$, the algorithm outputs a deterministic non-membership certificate $g^{\ord(g)} = 1 \ne h^{\ord(g)}$.

We follow the strict \textbf{zero-error Las Vegas convention}: every terminated run outputs an unconditionally correct answer. Whenever an internal check or final certificate fails due to an unlucky random choice, the run discards its working state and resamples fresh random bits. Randomness therefore affects only the probability distribution of the running time, never correctness.

Expected bit time counts the average number of bit operations on a fixed-tape uniform Turing machine equipped with a fair random bit source (including irreducibility verification and all preprocessing), working space counts the worst-case number of tape bits used, $\tO(\cdot)$ suppresses polylogarithmic factors in $2 + pn$, and $o(1)$ denotes a quantity tending to zero as the asymptotic complexity parameter grows. Logarithms without an explicit base may be taken in natural base (changing bases alters only $o(1)$ exponents). For any integer $b > 0$ and integer or vector $a$, $[a]_b \in \{0, 1, \dots, b - 1\}$ denotes least nonnegative residue modulo $b$ entrywise, and $\matnorm{A} = \max_{i, j} |A_{i, j}|$. Table~\ref{tab:notation} summarizes our global notation.

\begin{table}[htbp]
\centering
\caption{Summary of global notation across the explicit, implicit, and grouped algorithms.}
\label{tab:notation}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\textwidth}{@{}P{0.28\textwidth}L@{}}
\toprule
\textbf{Symbol} & \textbf{Meaning} \\
\midrule
$p, n, Q = p^n, B$ & Odd prime characteristic, extension degree, field size, and bit length $\lceil n\log_2 p\rceil$ \\
$f \in \F_p[T], \F, M$ & Monic irreducible degree-$n$ modulus, target field $\F_p[T]/(f)$, and group size $p^n - 1$ \\
$d, r_0 \in \{1, 2\}, \Delta_0$ & Auxiliary fiber degree ($n \mid d$), Kummer factor degree, and budget $\Delta_0 = 2r_0 d$ \\
$s = p^e, q = s^2, k, k_2$ & Auxiliary prime power ($s \ge 8\Delta_0 + 40$), square field size, $\F_q$, and $\F_{q^2}$ \\
$S_0, L, u \in (\Z/L\Z)^\times$ & $q^3$-smooth part and rough cofactor of $M = S_0 L$ (every $\ell \mid L$ has $\ell > q^3$), $u = s \bmod L$ \\
$J = \F_{q^d}, N = q^d - 1$ & Lang fiber extension $k(\alpha)$ containing $\F$ and its multiplicative group size \\
$E, E_1, \phi, P, \Rstar$ & Ordinary floor curve over $k$, degree-$d$ quotient $E/\langle Q\rangle$, Lang point $(\alpha, \beta)$, and $\phi(P)$ \\
$\Gamma, G, T_1, T_0, I$ & $E_1(k_2)$, $E_1(k)$, twisted group $\ker(1 - \sigma)$, odd-order $2T_1$, and $(T_0 \setminus \{O\})/\{\pm 1\}$ \\
$\cP, \rho = q + 1, \cD, \cS$ & Projective line $\PP^1(k_2)$, circle weight, degree-$2$ divisor pencil on $X$, and $m$ tangent pairs \\
$A_{\mathrm{tr}}, C_0, B_0, H_1, H_0$ & Root-multiplicity matrix, transfer block $(q^3 + 1)I - qA_{\mathrm{tr}}$, top block, circle rows, and stack \\
$\cO = \Z_{(\ell)}, \fa = L\cO, \cM_\ell$ & Localization of $\Z$ at prime $\ell \mid L$, local ideal $L\cO$, and rank-$c$ row module of $H_0$ \\
$Q_s, U, K, A$ & Weight bound $2^{\lfloor\log_2(q^3)\rfloor}$, random Toeplitz matrix, row-combination matrix, and $B_0 + pUK$ \\
$\ell_0, b_0, a, H, k_0 = \F_a$ & Implicit/grouped tower parameters with $a = p^{b_0}$ and $q = a^H = n^{2 + o(1)}$ \\
$\omega_{\Q}$ & Exponent of square matrix multiplication over $\Q$ ($\omega_{\Q} \le 9/4$ by~\cite{amanov}) \\
\bottomrule
\end{tabularx}
\end{table}

Following~\cite[Eq.~(2.1)]{liu}, set
\[
d = \begin{cases}
6 & \text{if } n \in \{1, 2\}, \\
8 & \text{if } n = 4, \\
\lcm(2, n) & \text{if } n = 3 \text{ or } n \ge 5,
\end{cases}
\qquad
r_0 = \begin{cases}
1 & \text{if } 4 \nmid n, \\
2 & \text{if } 4 \mid n,
\end{cases}
\qquad
\Delta_0 = 2r_0 d.
\]
For the explicit algorithms (Sections~\ref{sec:explicit}--\ref{sec:convolution}), let $s = p^e$ ($e \ge 1$) be the \emph{least} power of $p$ satisfying $s \ge 8\Delta_0 + 40 = 16r_0 d + 40$, and put $q = s^2$ and $k = \F_q$ (giving $q = O(p^2 n^2)$, and $q = p^2$ whenever $p \ge 96n + 40$). For the implicit and grouped algorithms (Sections~\ref{sec:implicit}--\ref{sec:growth}), $s$ is rounded upward to a structured power of $p$ satisfying the same threshold $s \ge 8\Delta_0 + 40$, still writing $q = s^2 = n^{2 + o(1)}$.

By deterministic trial division over integers up to $q^3$, we extract all prime-power factors of $M$ at primes at most $q^3$ to factor
\[
M = p^n - 1 = S_0 L, \qquad \gcd(S_0, L) = 1,
\]
so that every prime divisor of $S_0$ is at most $q^3$ and every prime divisor $\ell \mid L$ satisfies $\ell > q^3$. Whenever $L = 1$, no elliptic curve or linear compression system is needed, and the smooth-part solver (Section~\ref{sec:interpolation}) finishes directly; we assume $L > 1$ throughout the cofactor-recovery analysis. Set
\[
J = \F_{q^d}, \qquad N = q^d - 1, \qquad u = (s \bmod L) \in (\Z/L\Z)^\times.
\]

Observe that when $d = 6$ ($n \in \{1, 2\}$), every prime divisor of $p^n - 1 \mid p^6 - 1$ is at most $p^2 + p + 1 < q^3$, forcing $L = 1$. Thus $L > 1$ automatically implies $d \ge 8$, $s \ge 168 > 136$, $q \ge 136^2$, and
\[
\#\{\ell \mid L\} \le \frac{\log_2 M}{\log_2(q^3)} \le \frac{n}{6e} < \sqrt{q}.
\]
Moreover, writing $s^d = p^{ed} = (1 + M)^{ed/n}$ and expanding binomially gives
\[
\frac{s^d - 1}{L} \equiv \frac{ed}{n}\, S_0 \pmod L,
\]
which is a unit in $\Z/L\Z$ because $d/n \in \{1, 2, 3, 6\}$, $e < s < q^3$, and $\gcd(S_0, L) = 1$.

The geometric objects over $k = \F_q$ come from~\cite[Theorem 4.1]{liu}: an ordinary cyclic elliptic curve $E/k$ of cardinality $m \in (q, q + 16d]$, a rational point $Q \in E(k)$ of order $d$, the separable quotient isogeny $\phi : E \to E_1 = E/\langle Q \rangle$, and a fiber point $P = (\alpha, \beta) \in E(J)$ satisfying
\[
\pi_q(P) = P + Q, \qquad \phi(P) = \Rstar \in E_1(k), \qquad J = k(\alpha).
\]
Writing $\pi = \pi_1$ for the $q$-power Frobenius endomorphism on $E_1$, we set
\[
k_2 = \F_{q^2}, \quad \Gamma = E_1(k_2), \quad \sigma = -\pi, \quad G = E_1(k) = \ker(1 + \sigma), \quad T_1 = \ker(1 - \sigma), \quad T_0 = 2T_1,
\]
where kernels are taken inside $\Gamma$. By construction, $|T_0|$ is odd, and Lang's connecting homomorphism induces a surjection $\iota : G \twoheadrightarrow \Z/d\Z$ with kernel $\phi(E(k))$ and $\iota(\Rstar) = 1$.

\subsection{Imported Prerequisites and $2$-Torsion Coordinate Normalization}\label{sec:assumptions}

To keep the mathematical boundary between~\cite{liu} and our randomized acceleration explicit, we collect all external results used from~\cite{liu} in a single formal assumption.

\begin{assumption}[Imported algebraic and geometric prerequisites from~\cite{liu}]\label{ass:imported}
In the notation of~\cite{liu} and Section~\ref{sec:notation}, under the threshold $s \ge 8\Delta_0 + 40$ and odd prime characteristic $p \ge 3$, the following three packages hold:
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
\item \emph{(Unique two-round Kummer recovery)} The polynomial interpolation and exponent-recovery theorem of~\cite[Theorem 3.1]{liu} over $(k, J)$.
\item \emph{(Unified curve and volcano pullback)} The deterministic construction and properties of $E$, $Q$, $\phi : E \to E_1$, $P = (\alpha, \beta)$, $\Rstar$, and the sample pullback $\varpi : \Omega_{\mathrm{int}} \twoheadrightarrow \Omega_*$ in~\cite[Theorem 4.1]{liu}.
\item \emph{(Elliptic-quartic relation and Gram identities)} The Segre quartic embedding, divisor-weight evaluation formula, boundary elimination, orthogonality, character norm modulo $L^2$, and quadratic-discriminant secant Gram symmetry of~\cite[Section 5]{liu}, specifically Equations~(5.2), (5.7), (5.9), and (5.10), Lemmas~5.2 and 5.3, and Proposition~5.4.
\end{enumerate}
\end{assumption}

We do not re-prove the statements in Assumption~\ref{ass:imported}. Reference~\cite{zhang} supplies only the characteristic-two architectural template; every odd-characteristic coordinate normalization, transfer block, rational comparison, quadratic-phase projection, and base-$p$ carry or lifting argument is established below.

Before assembling the integer relation matrix in Section~\ref{sec:relations}, we prove an elementary $2$-torsion normalization lemma showing that the shift parameter $b \in T_1[2] \setminus \{O\}$ in~\cite[Section 5.1]{liu} can always be chosen so that $c_b = \Rstar$, simplifying the auxiliary degree-$2$ morphism $F_b$ on $E_1$ directly to the Weierstrass $x$-coordinate.

\begin{lemma}[$2$-Torsion Coordinate Normalization on $E_1$]\label{lem:2torsion}
Under Assumption~\ref{ass:imported}, there exist a nonzero rational $2$-torsion point $b \in T_1[2] \setminus \{O\}$ and a point $\omega \in \Gamma = E_1(k_2)$ satisfying
\[
(1 + \sigma)\omega = b, \qquad (1 - \sigma)\omega = \Rstar, \qquad 2\omega = b + \Rstar.
\]
Consequently, $c_b = \omega - \sigma\omega = \Rstar$, the complete linear system $|[O] + [\Rstar - c_b]| = |2[O]|$ on $E_1/k$ is generated by the horizontal Weierstrass coordinate $x$, and under $U = t - \omega$ the bidegree-$(2, 2)$ Segre embedding $\jmath : X \hookrightarrow \PP^1 \times \PP^1$ of~\cite[Eq.~(5.2)]{liu} and its twisted rational structure normalize to
\[
U \longmapsto (x(U), x(U + \Rstar)), \qquad U \longmapsto -\pi(U) - \Rstar.
\]
\end{lemma}

\begin{proof}
Because $|T_0| = |2T_1|$ is odd and $|\Gamma| = |G|\,|T_1|$, counting fixed points of $1 - \sigma$ shows $(1 + \sigma)\Gamma = T_1$ and $(1 - \sigma)\Gamma \subseteq G = \ker(1 + \sigma)$. For any $b' \in T_1$, choose $\omega' \in \Gamma$ with $(1 + \sigma)\omega' = b'$ and define
\[
\delta : T_1 / 2T_1 \longrightarrow G / 2G, \qquad \delta(b' \bmod 2T_1) = (1 - \sigma)\omega' \bmod 2G.
\]
Replacing $\omega'$ by $\omega' + V_0$ ($V_0 \in G$) changes $(1 - \sigma)\omega'$ by $2V_0 \in 2G$, and replacing $b'$ by $b' + 2t$ ($t \in T_1$) shifts $\omega'$ by $t$ with $(1 - \sigma)t = O$; hence $\delta$ is a well-defined group homomorphism.

If $\delta(b' \bmod 2T_1) = 0$, then $(1 - \sigma)\omega' = 2V$ for some $V \in G$, placing $\omega' - V \in \ker(1 - \sigma) = T_1$ and giving $b' = (1 + \sigma)(\omega' - V) = 2(\omega' - V) \in 2T_1$, so $\delta$ is injective. Since $\sigma = -\pi$ coincides with $\pi$ on $2$-torsion, $T_1[2] = G[2]$ and $|T_1 / 2T_1| = |T_1[2]| = |G[2]| = |G / 2G|$, proving that $\delta$ is an isomorphism. Because $d$ is even and $\iota(\Rstar) = 1$, the class $\Rstar \bmod 2G$ is nonzero in $G / 2G$. Since $T_0 = 2T_1$ has odd order, the nontrivial coset $\delta^{-1}(\Rstar \bmod 2G)$ contains a unique nonzero $2$-torsion representative $b \in T_1[2] \setminus \{O\}$. Adjusting its preimage $\omega$ by an element of $G$ achieves $(1 - \sigma)\omega = \Rstar$ alongside $(1 + \sigma)\omega = b$, whence $2\omega = b + \Rstar$.
\end{proof}

\section{Integer Relations, Compression, and Zero-Error Verification}\label{sec:relations}

This section converts the modular elliptic-quartic relations of~\cite{liu} into a small-coefficient integer linear system $H_0$, establishes how to extract the true discrete-logarithm table modulo $L$ from a rational compressed solution without denominator interference, and derives our two Las Vegas algorithms for arbitrary odd primes $p \ge 3$.

\subsection{The Small-Coefficient Integer Relation Matrix}\label{sec:relationmatrix}

Let $\cP = \PP^1(k_2)$ (of cardinality $q^2 + 1$) and put $\rho = q + 1$. With $F_b = x$ normalized via Lemma~\ref{lem:2torsion}, let $Z_y = x^*[y]$ denote the degree-$2$ fiber divisor of $x : E_1 \to \PP^1$ above $y \in \cP$, let $\tau_A$ denote translation by $A$, and write $\bar{y} = y^q$. For each $y \in \cP$, define the degree-$4$ divisor on $E_1$:
\[
\cC_y = \tau_{\Rstar} Z_y + \tau_{-2\Rstar} Z_{\bar{y}}.
\]
Under the twisted involution $U \mapsto -\pi(U) - \Rstar$ of Lemma~\ref{lem:2torsion}, the two degree-$2$ summands $\tau_{\Rstar} Z_y$ and $\tau_{-2\Rstar} Z_{\bar{y}}$ are exchanged; moreover, points $U \in \tau_{\Rstar} Z_y$ satisfy $U - \Rstar \in Z_y$ (summing to $2\Rstar$) while points $U \in \tau_{-2\Rstar} Z_{\bar{y}}$ satisfy $U + 2\Rstar \in Z_{\bar{y}}$ (summing to $-4\Rstar$), giving total group sum $-2\Rstar$ on $E_1$. Consequently, the complete linear system cuts out $\cC_y$ by a unique $k$-rational plane in $\PP^3$. Restricting this plane to the twisted rational locus $\{(X_1, X_1^q) : X_1 \in \cP\}$ yields a nonzero Hermitian circle polynomial whose root multiplicities at $x_0 \in \cP$ (summing to $\rho = q + 1$) define an integer transfer matrix $A_{\mathrm{tr}}(y, x_0)$.

By the divisor-weight evaluation formula of~\cite[Eq.~(5.7)]{liu}---using $w(U + V) = q^{-\iota(V)} w(U)$ for $V \in G$, matching the pole weights $\rho w(Z_\infty) = w(Z_\infty) + w(\tau_{-\Rstar} Z_\infty)$, and dividing out the common conjugation factor $2 \in (\Z/L\Z)^\times$---the true point-weight vector $v^*$ of~\cite[Lemma 5.2]{liu} satisfies
\[
A_{\mathrm{tr}} v^* \equiv (q^{-1} + q^2)v^* \pmod L, \qquad C_0 := (q^3 + 1)I - qA_{\mathrm{tr}}, \qquad C_0 v^* \equiv 0 \pmod L.
\]
Here $A_{\mathrm{tr}}$ and $C_0$ are $(q^2 + 1) \times (q^2 + 1)$ integer matrices indexed by $\cP$. Because $q$ is a power of $p$, reducing modulo $p$ annihilates both $q^3$ and $qA_{\mathrm{tr}}$, leaving $C_0 \equiv I \pmod p$.

Next, let $I$ be a set of representatives of $T_0 \setminus \{O\}$ modulo $\pm 1$, so $h_I = |I| = O(q)$, and write each $i \in I$ uniquely as $i = 2r_i$ with $r_i \in T_0 \setminus \{O\}$ (since $|T_0|$ is odd). To avoid large powers of $s$ in matrix entries, introduce $d$ auxiliary scalar variables $w_{i, j}$ ($j \in \Z/d\Z$) for each $i \in I$, placed after the $q^2 + 1$ point variables $v$. The total number of columns is
\[
c = q^2 + 1 + h_I d = \Theta(q^2).
\]
Define the $c \times c$ top integer block $B_0$ by imposing the rows
\[
C_0 v = 0, \qquad w_{i, j} - s w_{i, j+1} = 0 \quad (i \in I,\; j \in \Z/d\Z),
\]
ordered so that $B_0 \equiv I_c \pmod p$ holds identically.

Finally, recall from~\cite[Section 5.2]{liu} the set $\cN = \{t \in \Gamma : t + \sigma t = b\}$ ($|\cN| = m$), the $\rho$-element pencil $\cD = \{v_b(t) = [t] + [b - t]\}$ on $X$, the index map $j(t) = \iota(t - \sigma t) \in \Z/d\Z$, the exceptional tangent-pair set $\cS \subset \cD^2$ of size $m$, the diagonal weight $W_{D, E'} = 1 + q[(D, E') \in \cS] \in \{1, \rho\}$, and the boundary-eliminated incidence matrix $M_{r_i}$ of~\cite[Eq.~(5.9)]{liu}. Writing
\[
J_i(D) = \sum_{\substack{t \in \cN \\ v_b(t) = D}} w_{i, j(t)},
\]
we assemble the integer relation block $H_1$ by including, for each $i = 2r_i \in I$ and each grid cell $(D, E') \in \cD^2$, the row
\begin{equation}\label{eq:row}
\rho (M_{r_i} v)_{D, E'} - \frac{\rho}{W_{D, E'}}\bigl(J_i(D) + J_i(E')\bigr) = 0.
\end{equation}
On non-tangent rows ($W_{D, E'} = 1$), the boundary entries $(I + J')/\rho - I J'$ of $M_{r_i}$ become integers $(I + J') - \rho I J'$ upon multiplication by $\rho$; on tangent rows ($W_{D, E'} = \rho$), $M_{r_i}$ has $\{0, 1\}$-entries and $\rho / W_{D, E'} = 1$, so every coefficient of $H_1$ is an integer. Let $H_0 = \binom{B_0}{H_1}$ be the vertical stack of $B_0$ and $H_1$.

Recall from~\cite[Lemma 5.2 and Theorem 5.1]{liu} that for every surjective group homomorphism $\Lambda : J^\times \twoheadrightarrow \Z/L\Z$, there exist a true point vector $v^*$ and shifted true scalars $d_i^* \in \Z/L\Z$ ($i \in I$, with $d_{-i}^* = d_i^*$) generating the unit ideal of $\Z/L\Z$ and satisfying
\[
2u^{-1}\bigl(d_{i(z)}^* - d_{i(z_0)}^*\bigr) = \Lambda\!\left(\frac{\alpha - z}{\alpha - z_0}\right) \qquad (z \in \Omega_*),
\]
where $z, z_0 \in \Omega_*$ and $U_z$ follow the sample notation of~\cite[Section 5]{liu}.

\begin{lemma}[Properties of the Integer Relation Matrix]\label{lem:relation-matrix}
Under Assumption~\ref{ass:imported}, the stacked integer matrix $H_0 = \binom{B_0}{H_1}$ has $O(q^3)$ rows, $c = \Theta(q^2)$ columns, and $O(q^4)$ nonzero entries, each entry being an integer of $O(\log q)$ bits, with top $c \times c$ block $B_0 \equiv I_c \pmod p$. Moreover, the true lifted vector
\[
x^* = \bigl(v^*, (u^{-j} d_i^*)_{i \in I,\; j \in \Z/d\Z}\bigr)
\]
satisfies $H_0 x^* \equiv 0 \pmod L$.
\end{lemma}

\begin{proof}
The congruence $B_0 \equiv I_c \pmod p$ follows immediately from $C_0 \equiv I \pmod p$ and $p \mid s$. Substituting $x^*$ into $C_0 v = 0$, into $w_{i, j} - s w_{i, j+1} = 0$ (using $u \equiv s \pmod L$ and $u^d \equiv s^d \equiv 1 \pmod L$), and into~\eqref{eq:row} (using~\cite[Eq.~(5.10)]{liu}, namely $M_{r_i} v^* \equiv d_i^* \Psi \pmod L$ with $\Psi_{D, E'} = (h_0(D) + h_0(E'))/W_{D, E'}$) yields $H_0 x^* \equiv 0 \pmod L$.

For the row and sparsity bounds, $B_0$ has $c = O(q^2)$ rows and at most $\rho + 1 = q + 2$ nonzeros per row ($O(q^3)$ nonzeros total). In $H_1$, there are $h_I \rho^2 = O(q^3)$ rows; each Hermitian circle has at most $q + 1$ support points, boundary corrections touch only the supports of two degree-$2$ divisors (at most $4$ columns), and each sum $J_i(D)$ or $J_i(E')$ involves at most $2$ variables $w_{i, j(t)}$. Hence $H_1$ has $O(q^3)$ rows with $O(q)$ nonzeros per row, giving $O(q^4)$ total nonzero entries across $H_0$, each bounded in magnitude by $O(q^3)$ ($O(\log q)$ bits).
\end{proof}

\subsection{Rational Comparison Over $\Z_{(\ell)}$ and the Local Sampling Space}\label{sec:rational}

Fix any prime divisor $\ell \mid L$ (so $\ell > q^3$), let $\cO = \Z_{(\ell)}$ denote the ring of rational numbers whose denominators are coprime to $\ell$, and set $\fa = L\cO = \ell^{v_\ell(L)} \cO$. We now prove that any rational vector $z \in \Q^c$ mapping under $H_0$ into $\cO$-integral entries automatically yields a scalar multiple of $(d_i^*)_{i \in I}$ modulo $\fa$ on its scalar components---even when the rational point components $v$ have large powers of $\ell$ in their denominators.

\begin{lemma}[Rational Comparison Without Point-Coordinate Integrality]\label{lem:rational-comparison}
Let $z = (v, w) \in \Q^c$ be any rational vector such that every entry of $H_0 z$ belongs to $\cO$. Then every scaled coordinate $b_i := L w_{i, 0}$ ($i \in I$) belongs to $\cO$, and the residue vector $(b_i)_{i \in I} \bmod \fa$ is a scalar multiple of the true table $(d_i^*)_{i \in I} \bmod L$.
\end{lemma}

\begin{proof}
\stephead{Step 1: Closed-chain integrality of $b_i$}
For each $i \in I$, the closed-chain rows of $B_0 z$ lie in $\cO$, meaning $w_{i, j} - s w_{i, j+1} \in \cO$ for all $j \in \Z/d\Z$. Since $s = p^e < q < \ell$ is a unit in $\cO$, telescoping around the length-$d$ cycle gives
\[
w_{i, j} - s^{-j} w_{i, 0} \in \cO, \qquad (1 - s^d) w_{i, 0} \in \cO.
\]
By Section~\ref{sec:notation}, $(s^d - 1)/L$ is invertible modulo $L$ and hence lies in $\cO^\times$. Dividing $(s^d - 1)w_{i, 0} \in \cO$ by $(s^d - 1)/L \in \cO^\times$ proves $b_i = L w_{i, 0} \in \cO$, and multiplying $w_{i, j} - s^{-j} w_{i, 0} \in \cO$ by $L$ gives $L w_{i, j} \equiv s^{-j} b_i \pmod{\fa}$.

\stephead{Step 2: Exact Gram and orthogonality identities over $\Q$}
Choose integer representatives in $\Z$ for the modulo-$L^2$ character sums $h_0(D)$ of~\cite[Lemma 5.3]{liu}. Because $\sum_{D \in \cD} h_0(D) \equiv 0 \pmod{L^2}$, subtracting the total integer sum from a single representative produces an integer vector $h_0' \in \Z^{\cD}$ congruent to $h_0$ modulo $L^2$ whose coordinates sum to \emph{exact zero} in $\Z$:
\[
\sum_{D \in \cD} h_0'(D) = 0, \qquad \Psi'_{D, E'} := \frac{h_0'(D) + h_0'(E')}{W_{D, E'}} \in \Q, \qquad M_i := M_{r_i}.
\]
Then three exact relations hold over $\Q$:
\begin{equation}\label{eq:identities}
M_i\trans W \Psi' = 0, \qquad M_i\trans W M_j = M_j\trans W M_i \quad (i \ne j), \qquad (\Psi')\trans W \Psi' \in L\cO^\times.
\end{equation}
The first equality holds identically over $\Q$ because every column of $M_i$ has constant row sums and constant column sums across $\cD \times \cD$ ($1$ on interior columns and $1/\rho$ on boundary columns), while $(W\Psi')_{D, E'} = h_0'(D) + h_0'(E')$ and $\sum_D h_0'(D) = 0$ in $\Z$. The second equality holds identically over $\Q$ because the entrywise quadratic-discriminant eigenline count of~\cite[Proposition 5.4]{liu} equates pure rational combinations of integer point counts, equality indicators, and the rational weight $1/\rho$, with no modular reduction. The third relation follows from the modulo-$L^2$ norm formula~\cite[Eq.~(5.11)]{liu} together with $(q - \widehat{u}^2)/L \in \cO^\times$ and $2, m, \rho, q - \widehat{u}^{-2} \in \cO^\times$ (\cite[Lemma 2.1]{liu}).

\stephead{Step 3: Elimination of rational point variables}
Dividing~\eqref{eq:row} by $\rho \in \cO^\times$, multiplying by $L$, and using $L w_{i, j} \equiv s^{-j} b_i \pmod{\fa}$ places the defect vector $e_i := M_i(Lv) - b_i \Psi'$ in $\fa^{\rho^2}$. Likewise, taking arbitrary integer lifts of $v^*$ and $d_j^*$ places $e_j^* := M_j v^* - d_j^* \Psi'$ in $\fa^{\rho^2}$. Because $W = \diag(W_{D, E'})$ has integer entries, the skew combination satisfies
\[
(e_i)\trans W e_j^* - (e_j)\trans W e_i^* \in \fa^2 = L^2\cO.
\]
Expanding this difference over $\Q$ and applying the first two exact identities of~\eqref{eq:identities} cancels $Lv$ and $v^*$ \emph{identically}---regardless of any powers of $\ell$ dividing the denominators of $v$---leaving
\[
(b_i d_j^* - b_j d_i^*)(\Psi')\trans W \Psi' \in L^2\cO.
\]
Dividing by $(\Psi')\trans W \Psi' \in L\cO^\times$ places every $2 \times 2$ minor $b_i d_j^* - b_j d_i^*$ in $L\cO = \fa$. Since $(d_j^*)_{j \in I}$ generates the unit ideal of $\Z/L\Z$, there exist integers $a_j$ with $\sum_{j \in I} a_j d_j^* \equiv 1 \pmod L$; multiplying $b_i d_j^* \equiv b_j d_i^* \pmod{\fa}$ by $a_j$ and summing over $j$ gives
\[
b_i \equiv \Bigl(\sum_{j \in I} a_j b_j\Bigr) d_i^* \pmod{\fa}
\]
for all $i \in I$.
\end{proof}

To ensure that random row compression preserves the hypothesis $H_0 z \in \cO^{\mathrm{rows}}$ of Lemma~\ref{lem:rational-comparison} at every prime $\ell \mid L$, we formulate rank preservation inside the local row module generated by $H_0$.

\begin{lemma}[Local Row-Module Sampling Space]\label{lem:sample-space}
For each prime $\ell \mid L$, let $\cM_\ell \subseteq \cO^c$ be the $\cO$-module generated by all rows of $H_0$. Because $B_0$ is nonsingular over $\Q$, $\cM_\ell$ is a free $\cO$-module of rank $c$. Fix an $\cO$-basis of $\cM_\ell$, express every row of $H_0$ in this basis, and reduce coordinates modulo $\ell$; the resulting coordinate matrix $\overline{H}_0$ over $\F_\ell$ has full column rank $c$. Any integer matrix whose rows belong to $\cM_\ell$ and contain $c$ rows of full rank $c$ in this modulo-$\ell$ coordinate representation generates all of $\cM_\ell$ over $\cO$.
\end{lemma}

\begin{proof}
Because $B_0 \equiv I_c \pmod p$ satisfies $\det B_0 \ne 0$, the finitely generated torsion-free module $\cM_\ell \subseteq \cO^c$ over the principal ideal domain $\cO = \Z_{(\ell)}$ is free of full rank $c$. Recording all rows of $H_0$ in an $\cO$-basis of $\cM_\ell$ produces a surjective $\cO$-linear map onto $\cO^c$, so reducing modulo the maximal ideal $\ell\cO$ yields a matrix $\overline{H}_0$ over $\F_\ell$ of column rank $c$. If $c$ integer row combinations have nonvanishing coordinate determinant modulo $\ell$, that determinant lies in $\cO^\times$, so those $c$ rows form an $\cO$-basis of $\cM_\ell$.
\end{proof}

We stress that the local bases of $\cM_\ell$ appear \emph{exclusively in the probability analysis}: the algorithm itself manipulates pure integer matrices without knowing the prime factorization of $L$. For example, if in dimension $c = 1$ a crucial row is $(\ell) \in \Z^1$, reducing directly modulo $\ell$ yields $0$ and loses the constraint $\ell z \in \cO$; in the local module $\cM_\ell = \ell\cO$ with basis $\ell$, however, $(\ell)$ has local coordinate $1 \bmod \ell \ne 0$, faithfully representing the direction that compression must preserve.

\subsection{Toeplitz Square Compression and Zero-Error Verification}\label{sec:compress}

Both the explicit and implicit algorithms first form an integer matrix $K \in \Z^{m_K \times c}$ ($m_K \ge c$) consisting of $B_0$ stacked with integer linear combinations of rows of $H_1$. Assuming $\overline{K}$ has full column rank $c$ in $\cM_\ell$-coordinates at every $\ell \mid L$, sample $m_K + c - 1$ independent uniform integers $t_{1-c}, \dots, t_{m_K - 1} \in [0, Q_s)$ and set
\[
U_{i, j} = t_{j - i}, \qquad A = B_0 + p U K \in \Z^{c \times c}, \qquad Q_s = 2^{\lfloor \log_2(q^3) \rfloor}.
\]
Then $q^3 / 2 < Q_s \le q^3 < \ell$, $A \equiv B_0 \equiv I_c \pmod p$ holds unconditionally, every row of $A$ lies in $\cM_\ell$, and multiplying $U$ by any vector reduces to a single integer convolution.

\begin{lemma}[Toeplitz Square Compression]\label{lem:toeplitz}
If $K$ has full column rank $c$ in local $\cM_\ell$-coordinates at every $\ell \mid L$, then $A = B_0 + p U K$ generates $\cM_\ell$ simultaneously for all $\ell \mid L$ with probability at least $1 - \#\{\ell \mid L\}\, c / Q_s$. More generally, if the construction of $K$ fails at any single prime $\ell \mid L$ with probability at most $\eta_0$, then $A$ preserves all local row modules $\cM_\ell$ outside total probability at most $\#\{\ell \mid L\}(\eta_0 + c / Q_s)$.
\end{lemma}

\begin{proof}
Fix $\ell \mid L$ and pass to $\cM_\ell$-basis coordinates modulo $\ell$. The determinant $P(t) = \det(\overline{B}_0 + p U \overline{K}) \in \F_\ell[t_{1-c}, \dots, t_{m_K - 1}]$ has total degree at most $c$, and its homogeneous degree-$c$ component equals $p^c \det(U \overline{K})$ (with $p^c \ne 0$ in $\F_\ell$ since $p < q^3 < \ell$). Assign positive weight $w(t_r) = (c + r)^2$ to each variable $t_r$, and expand via Cauchy--Binet:
\[
\det(U \overline{K}) = \sum_{1 \le s_1 < \dots < s_c \le m_K} \det(U_{[c], S})\, \det(\overline{K}_{S, [c]}).
\]
For any strictly increasing row tuple $S = (s_1 < \dots < s_c)$, expanding $\det(U_{[c], S})$ pairs row $i$ with $s_{\sigma(i)}$, producing total weight
\[
\sum_{i=1}^c (c + s_{\sigma(i)} - i)^2.
\]
Because removing any inversion strictly decreases the sum of squares, the identity permutation $\sigma = \mathrm{id}$ achieves the unique strict minimum weight $\sum_{i=1}^c (c + s_i - i)^2$ inside $\det(U_{[c], S})$.

Next, select the lexicographically first basis $S^* = (s_1^* < \dots < s_c^*)$ of rows of $\overline{K}$ greedily from top to bottom. By linear independence exchange, every $c$-element row basis $S$ of $\overline{K}$ satisfies $s_i^* \le s_i$ for all $1 \le i \le c$, with strict inequality at some index whenever $S \ne S^*$. Since $c + s_i^* - i \ge c + 1 - i > 0$, the monomial
\[
\prod_{i=1}^c t_{s_i^* - i}
\]
attains the strict unique minimum weight across all nonzero terms in Cauchy--Binet, with nonzero coefficient $\det(\overline{K}_{S^*, [c]}) \ne 0$. Thus $P(t)$ is not identically zero over $\F_\ell$. Since each $t_r$ is uniform on $[0, Q_s)$ with $Q_s < \ell$, the Schwartz--Zippel per-variable root bound gives failure probability at most $c / Q_s$ at $\ell$, and a union bound over all $\ell \mid L$ completes the proof.
\end{proof}

\begin{lemma}[Random Right-Hand Side and Zero-Error B\'ezout Verification]\label{lem:verification}
Conditioned on $A$ generating $\cM_\ell$ for all $\ell \mid L$, sample an independent uniform vector $y \in [0, Q_s)^c$ and solve $Az = y$ over $\Q$. With probability at least $1 - \#\{\ell \mid L\} / Q_s$, the rational quantities $b_i = L(A^{-1}y)_{i, 0}$ ($i \in I$) lie in $\cO$ at every $\ell \mid L$ and reduce modulo $L$ (after clearing denominators by any $\Delta$ with $\gcd(\Delta, L) = 1$) to a common unit multiple of $(d_i^*)$ in $(\Z/L\Z)^\times$.

Conversely, given any candidate table $\beta_z \in \Z/L\Z$ ($z \in \Omega_*$), execute the following deterministic verification:
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
\item Compute $G_z = \Nm_{J/\F}((\alpha - z)/(\alpha - z_0)) \in \F^\times$ and $V_z = G_z^{S_0} \in \F^\times$ for all $z \in \Omega_*$.
\item Run the extended Euclidean algorithm to find integers $a_z$ satisfying $\sum_{z \in \Omega_*} a_z \beta_z \equiv 1 \pmod L$; \textbf{reject} if $\gcd(\{\beta_z\} \cup \{L\}) \ne 1$.
\item Compute $V = \prod_{z \in \Omega_*} V_z^{a_z} \in \F^\times$ and check whether $V^{\beta_z} = V_z$ holds for every $z \in \Omega_*$; \textbf{reject} if any equality fails, and \textbf{accept} otherwise.
\end{enumerate}
Every accepted table $(\beta_z)$ is guaranteed to be an exact common unit multiple in $(\Z/L\Z)^\times$ of the true logarithm table; if any check fails, the trial is discarded and resampled.
\end{lemma}

\begin{proof}
When the rows of $A$ generate $\cM_\ell$ over $\cO$, every row of $H_0$ is an $\cO$-linear combination of rows of $A$, so $Az = y \in \Z^c \subset \cO^c$ forces $H_0 z \in \cO^{\mathrm{rows}}$ at every $\ell \mid L$. By Lemma~\ref{lem:rational-comparison}, $b_i \in \cO$ and $(b_i) \equiv \kappa_\ell (d_i^*) \pmod{\fa}$ for some scalar $\kappa_\ell \in \cO/\fa$. Modulo $\ell$, $\kappa_\ell \bmod \ell$ is an $\F_\ell$-linear functional of $y$. Lifting $x^*$ to integers and evaluating at the integer vector $y^* = Ax^* / L \in \Z^c$ recovers $z = x^* / L$ and $b_i = d_i^*$ ($\kappa_\ell \equiv 1 \pmod\ell$), proving that this linear functional is nonzero and vanishes on uniform $y \in [0, Q_s)^c$ with probability at most $1 / Q_s$ per prime $\ell \mid L$.

For zero-error soundness of the verification test, \cite[Theorem 5.1]{liu} guarantees that $\{V_z : z \in \Omega_*\}$ generates the unique order-$L$ cyclic subgroup of $\F^\times$. If Steps~1--3 pass, then $V = \prod_z V_z^{a_z}$ lies in this order-$L$ subgroup and every generator $V_z = V^{\beta_z}$ lies in $\langle V \rangle$, forcing $\ord(V) = L$ and proving that $\beta_z \equiv \log_V(V_z) \pmod L$ differs from the true logarithm table by a single unit multiple in $(\Z/L\Z)^\times$. Conversely, every valid unit-scaled table passes Steps~2--3 identically (the primitive root used to define $\Lambda$ appears only in the analysis).
\end{proof}

Verification requires only $O(q)$ exponentiations in $\F^\times$ and extended Euclidean steps on $O(B)$-bit integers ($\tO(q B^2)$ bit operations total, keeping B\'ezout coefficients reduced modulo $L$). Even if bucketing, projection, Toeplitz compression, or denominator recovery failed silently, an erroneous table can never pass Lemma~\ref{lem:verification}.

\subsection{The Explicit Algorithm for Arbitrary Odd Primes}\label{sec:explicit}

For general odd primes $p \ge 3$, we construct $K$ explicitly by sparse randomized bucketing and solve $Az = y$ via high-order $p$-adic matrix lifting.

Allocate $m_B = 4c$ initially zero bucket rows. Each row of $H_1$ independently samples $a_0 = \lceil 8\log_2 c \rceil$ bucket indices in $\{1, \dots, 4c\}$ uniformly with replacement; for each sampled edge, it draws an independent uniform integer weight in $[0, Q_s)$ and adds the weighted row to that bucket. Stacking $B_0$ above the $4c$ bucket rows defines $K \in \Z^{5c \times c}$.

\begin{lemma}[Hall-Matching Bucket Compression]\label{lem:bucketing}
At each prime $\ell \mid L$, the probability that the $c$ basis rows of $\overline{H}_0$ fail to admit a matching into distinct rows of $\overline{K}$ is at most
\[
\sum_{j=2}^c \binom{c}{j} \binom{4c}{j - 1} \left(\frac{j - 1}{4c}\right)^{a_0 j} \le \sum_{j=2}^c \bigl(4c^2 4^{-a_0}\bigr)^j = O(c^{-4}).
\]
Conditioned on a matching existing, random edge weights fail to preserve rank $c$ modulo $\ell$ with probability at most $c / Q_s$. Combining Lemmas~\ref{lem:toeplitz}--\ref{lem:verification}, the cumulative failure probability prior to denominator recovery is $O(q^{-1/2})$.
\end{lemma}

\begin{proof}
Fix $c$ rows of $H_0$ forming a basis in local $\cM_\ell$-coordinates. Any rows belonging to $B_0$ survive intact in the top block of $K$. If the remaining basis rows from $H_1$ fail to match into distinct buckets among $\{1, \dots, 4c\}$, Hall's Marriage Theorem yields a subset of $j \in \{2, \dots, c\}$ rows whose bucket neighborhood has size at most $j - 1$ (for $j = 1$, every row has $a_0 \ge 1$ neighbors). Taking a union bound over all $\binom{c}{j}$ row subsets and $\binom{4c}{j - 1}$ bucket subsets gives the stated sum, which is $O(c^{-4})$ since $4^{-a_0} \le c^{-16}$.

Specializing matched edge weights to $1$ and all other weights to $0$ exhibits a nonzero $c \times c$ minor of $\overline{K}$, so Schwartz--Zippel bounds weight cancellation by $c / Q_s$. Summing over $\#\{\ell \mid L\} \le \sqrt{q}$ primes with $c = O(q^2)$ and $Q_s > q^3 / 2$ gives $O(q^{-1/2})$.
\end{proof}

\begin{lemma}[High-Order $p$-Adic Lifting for Rational Solutions]\label{lem:rational-solve}
Given $A \equiv I_c \pmod p$, choose $U_0 \ge \max\{2, Q_s, \matnorm{A}\}$ so $\log U_0 = O(\log q)$, and put $b_i = L(A^{-1}y)_{i, 0}$. The minimal positive common denominator $\Delta$ of $(b_i)_{i \in I}$ divides $|\det A|$, and $\Delta$ together with all reduced numerators and denominators of subset sums of $(b_i)$ is bounded by
\[
\cB = c L (c U_0)^c, \qquad \log\cB = O(c \log q).
\]
Moreover, storing only short $O(\log q)$-bit matrices across $O(\log c)$ lifting levels suffices to compute $(b_i \bmod P_0)_{i \in I}$ for the first precision modulus $P_0 = X^{K_*} > 16\cB^2$ ($K_* = O(c)$).
\end{lemma}

\begin{proof}
The magnitude bound $\cB$ follows from Cramer's rule and Hadamard's determinant inequality $|\det A| \le (c U_0)^c$. Following Birmpilis, Labahn, and Storjohann~\cite{birmpilis}, let $X = p^{j_0}$ be the least power of $p$ satisfying $X \ge 8c^2 U_0$. Starting from $A^{-1} \equiv I_c \pmod p$, repeated quadratic Newton steps $D \mapsto D(2I_c - AD)$ compute the standard representative $D_1 = A^{-1} \bmod X$, with exact integer defect $R_1 = (I_c - A D_1)/X$. Then iterate for $k = 1, 3, 7, \dots, 2^r - 1$:
\begin{equation}\label{eq:newton}
T_k = D_1 R_k^2 \bmod X, \qquad R_{2k+1} = \frac{R_k^2 - A T_k}{X}, \qquad D_{2k+1} = D_k(I_c + X^k R_k) + X^{2k} T_k.
\end{equation}
Direct substitution gives $A D_{2k+1} = (I_c - X^k R_k)(I_c + X^k R_k) + X^{2k} A T_k = I_c - X^{2k+1} R_{2k+1}$, where $X$ divides $R_k^2 - A T_k$ because $A T_k \equiv A D_1 R_k^2 \equiv R_k^2 \pmod X$. Using standard representatives in $[0, X)$ for $D_1$ and $T_k$, we have $\matnorm{R_1} \le c U_0 + 1 \le X/(2c)$ and inductively
\[
\matnorm{R_{2k+1}} \le \frac{c \matnorm{R_k}^2}{X} + c U_0 \le \frac{c(X/(2c))^2}{X} + \frac{X}{8c} \le \frac{X}{2c}.
\]

Consequently, only the short $O(\log q)$-bit matrices $D_1, R_k, T_k$ are ever stored. Letting $K_* = O(c)$ be the first index with $P_0 = X^{K_*} > 16\cB^2$, we evaluate $D_{K_*}(Ly) \bmod P_0$ recursively from~\eqref{eq:newton} without materializing $D_{K_*}$:
\[
v' = (v + X^k R_k v) \bmod X^{2k+1}, \qquad D_{2k+1} v = (D_k v' + X^{2k} T_k v) \bmod X^{2k+1},
\]
reading off the selected scalar coordinates $b_i \bmod P_0$ at the root.
\end{proof}

\begin{theorem}[Explicit Las Vegas Algorithm for Arbitrary Odd Primes]\label{thm:explicit}
Under Assumption~\ref{ass:imported}, for every odd prime $p \ge 3$ and every integer $n \ge 1$, there is a uniform zero-error Las Vegas algorithm that computes $\ord(g)$ and solves $g^x = h$ in $\F_{p^n}^\times$ (or outputs a certified non-membership witness) in expected bit time
\[
q^{2\omega_{\Q} + o(1)} \qquad \text{and working space} \quad \tO(q^4) \text{ bits},
\]
where $s = p^e$ is the least power of $p$ with $s \ge 8\Delta_0 + 40$ and $q = s^2 = O(p^2 n^2)$. Substituting $\omega_{\Q} \le 9/4$~\cite{amanov} yields expected bit time $(pn)^{9 + o(1)}$, simplifying to $p^{9 + o(1)}$ whenever $p \ge 96n + 40$.
\end{theorem}

\begin{proof}
\stephead{Step 1: Matrix assembly and base-$X$ digit splitting}
Construct $K$ by Lemma~\ref{lem:bucketing} ($O(q^4)$ nonzeros sorted in $\tO(q^4)$ bit time) and $A = B_0 + p U K$ by columnwise fast integer convolution~\cite{harvey} in $\tO(q^4)$ bit time and space. In the recursive vector evaluation of Lemma~\ref{lem:rational-solve}, split each entry of a length-$c$ multi-precision vector into $K_* = O(c)$ base-$X$ digits: multiplying a short $c \times c$ matrix ($R_k$ or $T_k$) by a $K_*$-digit vector reduces to multiplying a $c \times c$ matrix by a $c \times K_*$ matrix of $O(\log q)$-bit integers---whose uncarried products are bounded by $c X^2$, still $O(\log q)$ bits---followed by row-wise carry propagation across $O(\log c)$ recursion levels.

\stephead{Step 2: Uniform rational bilinear formulas and total complexity}
To realize the rational matrix multiplication exponent $\omega_{\Q}$ uniformly on a fixed Turing machine, enumerate all rational bilinear multiplication formulas whose binary description length is at most $\lfloor \log_2\log_2\log_2(c + 16) \rfloor$, expand their coefficients to verify the Brent bilinear identities, clear constant denominators at each block recursion level, and retain schoolbook multiplication as fallback. Every fixed rational formula of order $v$ and rank $r$ ($\log_v r \to \omega_{\Q}$) is eventually selected, and depth-first evaluation of subproducts uses $\tO(c^2) = \tO(q^4)$ bits of working space.

Combining $b_i \bmod P_0$ with subset-sum denominator recovery (Section~\ref{sec:lifting}), B\'ezout certification (Lemma~\ref{lem:verification}), and linear-space Kummer interpolation plus smooth Pohlig--Hellman (Section~\ref{sec:interpolation}) gives
\[
T_{\mathrm{explicit}} \le \tO(q^4) + c^{\omega_{\Q} + o(1)} + \tO(c^2) + \tO(q^4) = q^{2\omega_{\Q} + o(1)}, \qquad S_{\mathrm{explicit}} = \tO(q^4).
\]
Applying $\omega_{\Q} \le 9/4$ from~\cite{amanov} yields $q^{9/2 + o(1)} = (pn)^{9 + o(1)}$, and when $p \ge 96n + 40 \ge 8\Delta_0 + 40$ we have $e = 1$, $s = p$, and $q = p^2$, giving expected bit time $p^{9 + o(1)}$.
\end{proof}

\subsection{An Exact Finite-Group Convolution Variant}\label{sec:convolution}

To reduce working space from $\tO(q^4)$ to $\tO(q^3)$ for arbitrary odd primes $p$ while removing all reliance on fast matrix multiplication, we retain the sparse bucketing graph of Lemma~\ref{lem:bucketing} ($O(q^3 \log q)$ bits of bucket pointers and weights) without materializing $K$ or $A$, and solve $Az = y$ via the two-pass base-$p$ digit lifting of Section~\ref{sec:lifting}, which performs $\tO(q^2)$ matrix-vector products with $A$.

Every nondegenerate finite Hermitian circle in $H_1$ normalizes in $O(1)$ field operations to $\Nm_{k_2/k}(x - c_0) = t$ with center $c_0 \in k_2$ and norm radius $t \in k$. Given an $O(\log q)$-bit integer point vector $v$, define on the finite additive group $\cG = k_2 \times k \cong \F_p^{6e}$ (of size $N_0 = q^3$):
\[
F(x, z) = v(x)[z = 0], \qquad G_{\mathrm{norm}}(y, w) = [\Nm_{k_2/k}(y) = w].
\]
Then every nondegenerate circle sum is given simultaneously by the group convolution
\[
(F * G_{\mathrm{norm}})(c_0, t) = \sum_{\Nm_{k_2/k}(x - c_0) = t} v(x),
\]
while degenerate zero-radius points, affine trace lines ($q(q + 1)$ lines of $q$ points), infinity tangents, and boundary corrections accumulate directly in $\tO(q^3)$ bit time and space.

\begin{lemma}[Orbit-Compressed Exact Convolution on $\F_p^{6e}$]\label{lem:conv-orbit}
Exact integer convolution on $\cG = \F_p^{6e}$ ($N_0 = q^3$) with $O(\log q)$-bit integer inputs can be computed in $\tO(N_0)$ bit time and $\tO(N_0)$ bits of working space, uniformly in the odd prime $p$.
\end{lemma}

\begin{proof}
\stephead{Step 1: Cyclotomic ring and $\F_p^\times$-orbit frequency compression}
Choose $\tau = \Theta(\log q)$ so $2^\tau$ exceeds twice the maximum output magnitude, and work over the cyclotomic ring
\[
S_{\mathrm{cyc}} = R_0[Z] / (1 + Z + \dots + Z^{p-1}), \qquad R_0 = \Z/2^\tau\Z, \qquad \zeta = Z \bmod \Phi_p(Z).
\]
Because $p$ is odd, $p \in R_0^\times$ and $\sum_{i < p} \zeta^{it} = 0$ for $t \not\equiv 0 \pmod p$, so the multidimensional DFT and inverse DFT over $\F_p^{6e}$ are exact over $S_{\mathrm{cyc}}$.

Naively storing $N_0$ elements of $S_{\mathrm{cyc}}$ (each occupying $p - 1$ slots of $R_0$) would incur an extra factor of $p$. Instead, transform one $\F_p$-coordinate axis at a time and exploit Galois symmetry: for any integer input, the partial DFT $\widehat{f}$ at any nonzero frequency prefix $\xi$ satisfies
\[
\widehat{f}(c\xi) = \sigma_c\bigl(\widehat{f}(\xi)\bigr) \qquad (c \in \F_p^\times,\; \sigma_c(\zeta) = \zeta^c).
\]
Storing $\widehat{f}$ \emph{only} at the canonical orbit representative $\xi$ whose first nonzero coordinate equals $1$ uses $p - 1$ base-ring slots per size-$(p - 1)$ orbit (and $1$ slot of $R_0$ for $\xi = 0$), keeping total memory identically equal to $N_0$ slots of $R_0$ ($\tO(N_0)$ bits) at every stage. Pointwise multiplication preserves canonical representatives.

\stephead{Step 2: Bluestein chirp transform and zero-prefix inversion}
Along each length-$p$ transform line with a nonzero prefix $\xi \ne 0$, Bluestein's chirp identity (using $2^{-1} \equiv (p + 1)/2 \pmod p$)
\[
\zeta^{ij} = \zeta^{i^2/2}\, \zeta^{-(i - j)^2/2}\, \zeta^{j^2/2}
\]
converts the length-$p$ DFT into a cyclic convolution over $S_{\mathrm{cyc}}$ costing $\tO(p^2)$ bit operations per line; across at most $N_0 / (p(p - 1))$ nonzero-prefix lines per axis, this totals $\tO(N_0)$ bit operations.

Along a zero-prefix line ($\xi = 0$), the inputs $c_0, \dots, c_{p-1}$ lie in $R_0$ and require only $y_0 = \sum_{j=0}^{p-1} c_j \in R_0$ (for frequency $0$) and $\sum_{j=0}^{p-1} c_j \zeta^j = \sum_{j=0}^{p-2}(c_j - c_{p-1})\zeta^j \in S_{\mathrm{cyc}}$ (for canonical frequency $1$). Conversely, reading off $h_j = c_j - c_{p-1}$ for $0 \le j \le p - 2$ and setting $h_{p-1} = 0$ inverts the zero-prefix transform via
\[
c_j = p^{-1}\Bigl(y_0 + p h_j - \sum_{i=0}^{p-1} h_i\Bigr) \in R_0
\]
in $O(p)$ ring operations. Processing the $6e$ axes in sorted order uses $\tO(N_0)$ bit time and space, and taking centered representatives modulo $2^\tau$ recovers the exact integer convolution.
\end{proof}

\begin{theorem}[Fast-Matrix-Multiplication-Free Convolution Variant]\label{thm:convolution}
Under Assumption~\ref{ass:imported}, for every odd prime $p \ge 3$ and every $n \ge 1$, there is a uniform zero-error Las Vegas algorithm solving the discrete logarithm problem in $\F_{p^n}^\times$ in expected bit time $\tO(q^5) = \tO(p^{10} n^{10})$ (simplifying to $\tO(p^{10})$ when $p \ge 96n + 40$) and working space $\tO(q^3) = \tO(p^6 n^6)$ bits, independent of $\omega_{\Q}$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:conv-orbit}, multiplying $A = B_0 + p U K$ by any $O(\log q)$-bit vector takes $\tO(q^3)$ bit time and $\tO(q^3)$ bits of space. Executing $\tO(q^2)$ base-$p$ digit-lifting steps (Section~\ref{sec:lifting}) takes $\tO(q^5)$ bit time and $\tO(q^3)$ space, dominating all auxiliary field, verification, and interpolation costs.
\end{proof}

\section{Implicit Compression and Digit Lifting}\label{sec:implicit}

When the odd prime $p$ is fixed, the explicit algorithm of Theorem~\ref{thm:explicit} still pays a constant factor of $p$ in $q = O(p^2 n^2)$ and runs in expected bit time $n^{9 + o(1)}$ and space $\tO(n^8)$. To lower these exponents to $n^{8 + o(1)}$ expected bit time and $n^{4 + o(1)}$ working space---and to extend the same bound up to $\log p = o(\log \log n)$---we choose $q = n^{2 + o(1)}$ over a medium-sized base field $k_0 = \F_a$ and evaluate matrix-vector products with $A$ \emph{implicitly} in $q^{2 + o(1)}$ bit time and space without ever storing the $O(q^4)$ nonzeros of $H_1$ or $A$.

\subsection{Tower Parameters and Quadratic-Phase Rank Projection}\label{sec:projection}

Fix the odd prime $p \ge 3$ (or assume $\log p = o(\log \log n)$) and define the subfield tower parameters
\[
\ell_0 = \bigl\lceil \log_p(8\Delta_0 + 40)^2 \bigr\rceil, \qquad b_0 = \max\bigl\{2, \lfloor (\log_p \ell_0)/3 \rfloor\bigr\},
\]
\[
a = p^{b_0}, \qquad H = 2\bigl\lceil \ell_0 / (2b_0) \bigr\rceil, \qquad \lambda = b_0 H, \qquad q = a^H = p^\lambda, \qquad k_0 = \F_a.
\]
Because $\lambda = b_0 H \ge \ell_0$, we have $q = p^\lambda \ge (8\Delta_0 + 40)^2$, so $s = p^{\lambda/2} = \sqrt{q}$ is a power of $p$ satisfying $s \ge 8\Delta_0 + 40$. Under $\log p = o(\log \log n)$, we have $b_0 \to \infty$, $a = \lambda^{1/3 + o(1)}$, $H = \lambda / b_0$, and $q = p^{\ell_0 + O(b_0)} = n^{2 + o(1)}$.

We index the rows of $H_1$ inside $X = k_0^j$ ($j \le 6H$, $N_X = a^j$) and project $X$ down one coordinate at a time while preserving rank modulo every prime $\ell \mid L$. Let $\KK = \overline{\F_\ell}$, fix a primitive $p$-th root of unity $\zeta \in \KK^\times$, and define the nontrivial additive character $\psi(t) = \zeta^{\Tr_{k_0/\F_p}(t)}$ on $k_0$.

\begin{lemma}[Quadratic-Phase Rank-Preserving Projection]\label{lem:projection}
Let $X = k_0^j$ ($N_X = a^j$). For any $r$-dimensional subspace $V \subseteq \KK^X$ ($r > 0$), there is a randomized $k_0$-dimension-reducing projection operator $P : \KK^X \to \KK^{k_0^{j-1}}$ satisfying
\begin{equation}\label{eq:projection}
\EE\bigl[r - \dim(PV)\bigr] \le 10r \left(\frac{r}{N_X}\right)^{1/(a - 1)}.
\end{equation}
\end{lemma}

\begin{proof}
\stephead{Step 1: Quadratic-phase Heisenberg operators and average intersection bound}
For each $x = (v, w) \in X \oplus X$, define the Heisenberg shift-and-phase operator $g_x : \KK^X \to \KK^X$ by
\[
(g_x f)(z) = \psi\!\left(w \cdot z + \frac{w \cdot v}{2}\right) f(z + v),
\]
where $2^{-1} \in k_0$ exists since $p$ is odd. Direct algebra shows that $g_x g_y$ is a nonzero scalar multiple of $g_{x + y}$ and that $g_{t_1 x} g_{t_2 x} = g_{(t_1 + t_2)x}$ holds identically for all $t_1, t_2 \in k_0$, removing the characteristic-two orthogonality requirement $w \cdot v = 0$.

For any fixed subspace $B \subseteq \KK^X$ and uniform $x \in X \oplus X$, consider $f_B(A) = \EE_x[\dim(A \cap g_x B)]$. Because subspace dimension satisfies $\dim((A_1 + A_2) \cap C) + \dim((A_1 \cap A_2) \cap C) \ge \dim(A_1 \cap C) + \dim(A_2 \cap C)$ for every $C$, $f_B$ is supermodular on subspaces and invariant under every $g_y$. Maximizing $f_B(A) / \dim A$ over nonzero subspaces $A$, supermodularity implies that the sum of two maximizers is again a maximizer; hence the unique maximal-dimension maximizer is invariant under all $g_y$. By additive-character orthogonality across $g_{(0, w)}$ (which spans all coordinate projections) and transitivity of translations $g_{(v, 0)}$, this invariant maximizer must be $\KK^X$ itself, giving
\[
f_B(A) = \EE_x\bigl[\dim(A \cap g_x B)\bigr] \le \frac{\dim A \cdot \dim B}{N_X}.
\]

\stephead{Step 2: Supermodular orbit collapse and transverse character projection}
For any $k_0$-indexed family of subspaces $U = (U_t)_{t \in k_0}$, define the expected sum-collapse functional
\[
\Phi(U) = \EE_x\!\left(\sum_{t \in k_0} \dim U_t - \dim \sum_{t \in k_0} g_{tx} U_t\right).
\]
The integrand equals the intersection dimension of $\bigoplus_{t \in k_0} U_t$ with the kernel of the fixed summation map, so $\Phi$ is jointly supermodular under componentwise sums and intersections. Fixing $i \in k_0$ and setting $U'_t = g_{(t - i)y} U_t$, translation invariance gives $2\Phi(U) \le \Phi(U + U') + \Phi(U \cap U')$.

Iterating this recurrence from $U_t = V$ bounds the unconditioned per-line loss by a geometric series with constant $5$, and conditioning on $v \ne 0$ inflates the expectation by at most a factor of $2$, yielding
\[
\frac{1}{a}\, \EE_{x \mid v \ne 0}\!\left[a r - \dim \sum_{t \in k_0} g_{tx} V\right] \le 10r \left(\frac{r}{N_X}\right)^{1/(a - 1)}.
\]
Sampling $\mu \in k_0$ uniformly and applying the orthogonal character idempotent $\Pi_\mu = a^{-1} \sum_{t \in k_0} \psi(t\mu) g_{tx}$ (restricted injectively to a hyperplane complement of $k_0 v$) defines $P$ and proves~\eqref{eq:projection}.
\end{proof}

Choose the least integer $d_* \ge 0$ satisfying
\[
a^{d_*} \ge c(240 H)^{a - 1}, \qquad \text{so that} \quad d_* \le 2H + o(H).
\]
Iterating Lemma~\ref{lem:projection} from $j \le 6H$ down to $d_*$ incurs conditional expected rank loss at most $1/(24H)$ of the current dimension per step across at most $6H$ steps, so a single projected block retains at least $\frac{3}{4}r$ dimensions in expectation. Superposing $\lceil 6\log_2 q \rceil$ independent blocks and applying the same bound inductively to the residual kernel subspace bounds the failure probability at each prime $\ell \mid L$ by
\[
c \cdot 4^{-\lceil 6\log_2 q \rceil} \le 2 q^{-10}.
\]

Because the composed address map $J_0 x \in k_0^{d_*}$ is $k_0$-linear and the accumulated phase exponent $\theta(x) \in k_0$ has total degree at most $2$, splitting each address into $a$ pure integer buckets indexed by $(J_0 x, \theta(x)) \in k_0^{d_* + 1}$ produces $q^{2 + o(1)}$ integer rows whose $\KK$-span contains the phase-weighted rows. Since matrix rank is invariant under field extension from $\F_\ell$ to $\KK = \overline{\F_\ell}$, full column rank $c$ descends directly to $\F_\ell$.

\subsection{Exact Base-$p$ Carry Summation and Implicit Matrix Multiplication}\label{sec:exactsum}

To multiply $A = B_0 + p U K$ by a short integer vector without materializing $H_1$ or $K$, we express all geometric and bucketing predicates as constant-degree polynomial systems over $k_0$ and evaluate the resulting integer sums exactly via $p$-adic Teichm\"uller lifting and base-$p$ carry propagation.

Let $X = (x, y, t)$ consist of $u_0 = O(H)$ coordinates in $k_0$, where the input vector $x$ and output address $y$ each have at most $2H + o(H)$ coordinates, let $P_1, \dots, P_{m_0} \in k_0[X]$ be $m_0 = O(H)$ polynomials of constant total degree, and let $v(x)$ be a table of $O(\log q)$-bit integers. Our goal is to evaluate the exact integer table
\begin{equation}\label{eq:sum}
w(y) = \sum_{x, t} v(x)\, \bigl[P_j(x, y, t) = 0 \text{ for all } 1 \le j \le m_0\bigr].
\end{equation}

\begin{lemma}[Exact Summation via Teichm\"uller Lifting and Closed-Loop Carries]\label{lem:exactsum}
For the tower parameters of Section~\ref{sec:projection} (or whenever $a$ satisfies the grouped conditions of Section~\ref{sec:grouped} with $b_0 \to \infty$), the exact integer sum in~\eqref{eq:sum} can be computed in $q^{2 + o(1)}$ bit operations and $q^{2 + o(1)}$ bits of working space, where $v$ enters only through its $O(\log q)$-bit integer entries.
\end{lemma}

\begin{proof}
\stephead{Step 1: Unramified $p$-adic lift and $\F_{a^6}$ distance amplification}
Choose $\tau = O(\lambda)$ so every output $|w(y)|$ is strictly smaller than $p^\tau / 2$, and form the unramified ring $S = (\Z/p^\tau\Z)[Z]/(\widetilde{f}_0)$, where $\widetilde{f}_0$ is a monic lift of the defining polynomial of $k_0$ ($S/pS = k_0$). Lift each $z \in k_0^\times$ to its unique Teichm\"uller $(a - 1)$-st root-of-unity representative $\langle z \rangle \in S^\times$, and set $\langle 0 \rangle = 0$.

Pack $P_1, \dots, P_{m_0}$ as the coefficients of a degree-$(m_0 - 1)$ univariate polynomial, evaluate at $m_0 + H$ distinct points of $\F_{a^6}$, and split each value back into its $6$ coordinates over $k_0$. This yields $m = 6(m_0 + H) = O(H)$ constant-degree polynomials $B_1, \dots, B_m \in k_0[X]$ such that all $B_j(X)$ vanish when every $P_j(X) = 0$, whereas at least $H$ of the $B_j(X)$ are nonzero whenever any $P_j(X) \ne 0$.

\stephead{Step 2: Truncated $p$-adic indicator polynomial}
For $0 \le i < b_0$, raise the coefficients of $B_j$ to the $p^i$-th power, lift them to $S$, and denote the result by $B_{ji} \in S[X]$. Define the digitwise Frobenius product
\[
Z_j(X) = \prod_{i=0}^{b_0 - 1} B_{ji}(X^{p^i})^{p - 1}.
\]
At lifted points $\langle X \rangle$, $Z_j$ reduces modulo $p$ to $B_j^{a - 1} \in \{0, 1\}$: if $B_j(X) \ne 0$, then $1 - Z_j$ is divisible by $p$; if $B_j(X) = 0$, each factor $B_{ji}(\langle X \rangle^{p^i})^{p - 1}$ contributes $p^{p - 1}$, so $Z_j$ is divisible by $p^{b_0(p - 1)}$. Putting $r = \lceil \tau / H \rceil$ and $s_0 = \lceil \tau / (b_0(p - 1)) \rceil$, the polynomial
\begin{equation}\label{eq:indicator}
\prod_{j=1}^m (1 - Z_j)^r \sum_{\substack{\nu \in \NN^m \\ \sum_j \nu_j < s_0}} \prod_{j=1}^m \binom{r + \nu_j - 1}{\nu_j} Z_j^{\nu_j}
\end{equation}
evaluates at Teichm\"uller points to \emph{exact $0$} or \emph{exact $1$} in $S$: if an equation fails, at least $H$ factors $1 - Z_j$ are divisible by $p$, annihilating the first product modulo $p^{rH}$ (and hence modulo $p^\tau$); if all equations hold, every term of total degree at least $s_0$ in the binomial inverse series for $\prod (1 - Z_j)^{-r}$ vanishes modulo $p^\tau$, leaving $1 \in S$.

Expanding~\eqref{eq:indicator} and grouping factors by Frobenius digit $i \in \{0, \dots, b_0 - 1\}$ produces at most
\[
(r + 1)^m \binom{m + s_0}{m} = q^{o(1)}
\]
terms of the form $\prod_{i=0}^{b_0 - 1} C_i(X^{p^i})$ with $\deg C_i \le D = O(p\lambda)$, where each $C_i$ has at most
\[
\binom{D + u_0}{u_0} \le \exp\bigl(O(H \log(2 + p b_0))\bigr) = q^{o(1)}
\]
monomials (since $b_0 \to \infty$).

\stephead{Step 3: Closed-loop base-$p$ carry sweep}
Splitting across the $2^{O(H)} = q^{o(1)}$ zero-coordinate support patterns restricts active variables to $k_0^\times$, where exponents reduce modulo $a - 1$ and internal-coordinate power sums equal $a - 1$ at exponent $0$ and $0$ otherwise. Compute input Teichm\"uller power sums
\[
\widehat{v}(e) = \sum_x v(x) \langle x \rangle^e
\]
axis by axis. For each product term $\prod_{i=0}^{b_0 - 1} C_i(X^{p^i})$, write $z_i$ for the $i$-th base-$p$ digit vector of $(e, f, 0)$ (input exponent $e$, output exponent $f$, internal exponent $0$) and $\alpha_i$ for a monomial exponent of $C_i$. Matching exponents modulo $a - 1 = p^{b_0} - 1$ is equivalent to unique nonnegative cyclic carries $s_0, \dots, s_{b_0 - 1}$ satisfying
\[
\alpha_i + s_i = z_i + p s_{i+1}, \qquad s_{b_0} = s_0, \qquad \|s_i\|_1 \le \bigl\lceil D / (p - 1) \bigr\rceil,
\]
determined coordinatewise by taking least nonnegative base-$p$ residues and unique quotients.

Enumerating the initial carry $s_0$ ($q^{o(1)}$ choices) and sweeping digit $i = 0, 1, \dots, b_0 - 1$ while keeping the current carry, the $i$ output digits already written ($d_y$ axes), and the $b_0 - i$ input digits not yet read ($d_x$ axes) maintains at most
\[
p^{(b_0 - i)d_x + i d_y} \le q^{2 + o(1)}
\]
states per step. Accepting states with $s_{b_0} = s_0$, evaluating inverse Teichm\"uller transforms on $y$ axis by axis, and taking centered residues modulo $p^\tau$ computes $w(y)$ in $q^{2 + o(1)}$ bit time and space.
\end{proof}

To apply Lemma~\ref{lem:exactsum} to $H_0$ and $A$, we express all geometric incidences as constant-degree equations over $k_0$:
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em,itemsep=2pt]
\item \emph{Quartic grid incidences:} A precomputed five-point projective frame writes the plane-section condition $D\trans F_r(x) E' = 0$ of~\cite[Proposition 5.4]{liu} using a constant number of field operations.
\item \emph{Transfer matrix $A_{\mathrm{tr}}$:} The root-multiplicity incidences of $\cC_y$ are obtained from the secondary quartic embedding $U \mapsto (x(U - \Rstar), x(U + 2\Rstar))$ via a fixed $k$-rational projective transformation.
\item \emph{Flags and field inversions:} Affine coordinates, infinity flags, zero tests, and field inverses ($\epsilon^2 = \epsilon$, $x\epsilon = 0$, $x v_{\mathrm{inv}} = 1 - \epsilon$, $\epsilon v_{\mathrm{inv}} = 0$) require $O(H)$ coordinates in $k_0$ and $O(H)$ constant-degree equations.
\end{enumerate}

\begin{lemma}[Implicit Matrix-Vector Multiplication]\label{lem:implicit-vec}
For the tower parameters of Section~\ref{sec:projection} and the compressed system $A = B_0 + p U K$, multiplying $A$ by any $O(\log q)$-bit integer vector $v \in \Z^c$ takes $q^{2 + o(1)}$ bit operations and $q^{2 + o(1)}$ bits of working space.
\end{lemma}

\begin{proof}
By the three geometric-to-polynomial encodings above, every geometric, address, and quadratic-phase condition is a constant-degree polynomial system of the form~\eqref{eq:sum}. Since there are $q^{2 + o(1)}$ buckets in total, each original row of $H_1$ is delivered to a single bucket per block, and all coefficients have $O(\log q)$ bits, Lemma~\ref{lem:exactsum} combined with integer convolution by $U$ evaluates $Av$ in $q^{2 + o(1)}$ bit time and space.
\end{proof}

\subsection{Two-Pass Base-$p$ Digit Lifting and Common-Denominator Recovery}\label{sec:lifting}

Because $A$ is no longer stored explicitly in Section~\ref{sec:implicit}, we replace the matrix high-order lifting of Lemma~\ref{lem:rational-solve} by streaming base-$p$ digit-by-digit vector lifting. Choose $P_0 = p^{e_{\mathrm{lift}}} > 16\cB^2$ with $e_{\mathrm{lift}} = \tO(c) = \tO(q^2)$, where $\cB = c L (c U_0)^c$ and $U_0 = q^{O(1)}$. For any positive integer multiplier $t = \sum_{j < e_{\mathrm{lift}}} t_j p^j$ ($t_j \in \{0, \dots, p - 1\}$), initialize $r_0 = 0 \in \Z^c$ and iterate step by step:
\begin{equation}\label{eq:digit}
v_j = [r_j + t_j y]_p, \qquad r_{j+1} = \frac{r_j + t_j y - A v_j}{p}, \qquad 0 \le j < e_{\mathrm{lift}}.
\end{equation}
Because $A \equiv I_c \pmod p$, every division by $p$ is exact in $\Z^c$. Multiplying~\eqref{eq:digit} by $p^j$ and summing telescopes to
\[
A \sum_{j < e_{\mathrm{lift}}} p^j v_j = t y - P_0 r_{e_{\mathrm{lift}}},
\]
so $(v_j)_{j < e_{\mathrm{lift}}}$ streams the exact base-$p$ digits of $t A^{-1} y \bmod P_0$, while the maximum row-sum remainder norm $\|r_j\|_\infty$ stays bounded at every step by
\[
\|r_{j+1}\|_\infty \le \frac{\|r_j\|_\infty + (p - 1)(\|y\|_\infty + \|A\|_\infty)}{p} \le \|y\|_\infty + \|A\|_\infty
\]
($O(\log q)$ bits per entry). We run~\eqref{eq:digit} in two passes over the same $(A, y)$:

\begin{enumerate}[label=(\arabic*),leftmargin=2.2em,itemsep=3pt]
\item \textbf{Pass 1 ($t = L$) and rational reconstruction of $\Delta$:} Sample $m_s = \lceil \log_2(q(1 + \lceil \log_2\cB \rceil)) \rceil = O(\log q)$ independent uniform subsets of $I$ (including each $i \in I$ independently with probability $1/2$), and accumulate only their $m_s$ modular subset sums $x_r \equiv a_r / b_r \pmod{P_0}$, where $|a_r|, b_r \le \cB$ and $p \nmid b_r$ (since $\det A \equiv 1 \pmod p$). Run the extended Euclidean algorithm on $(x_r, P_0)$ down to the first nonnegative remainder $v_{\mathrm{rem}} \le 2\cB$ with multiplier $t_{\mathrm{eea}}$ (taking $(v_{\mathrm{rem}}, t_{\mathrm{eea}}) = (x_r, 1)$ if $x_r \le 2\cB$ initially). Consecutive convergent determinants give $0 < |t_{\mathrm{eea}}| \le P_0 / (2\cB)$ and hence
\[
b_r v_{\mathrm{rem}} - a_r t_{\mathrm{eea}} \equiv 0 \pmod{P_0}, \qquad |b_r v_{\mathrm{rem}} - a_r t_{\mathrm{eea}}| \le 2\cB^2 + \frac{P_0}{2} < P_0,
\]
forcing $v_{\mathrm{rem}} / t_{\mathrm{eea}} = a_r / b_r$ in $\Q$. Let $\Delta'$ be the least common multiple of the $m_s$ reduced denominators, and check $\gcd(\Delta', L) = 1$.

\item \textbf{Pass 2 ($t = L\Delta'$):} Run~\eqref{eq:digit} a second time with multiplier $t = L\Delta'$, accumulating on the fly only the selected scalar coordinates $\Delta' b_i \bmod L$ ($i \in I$) together with the carry comparison against $(P_0 - 1)/2$ so that $P_0 \bmod L$ is subtracted whenever the centered integer representative is negative.
\end{enumerate}

\begin{lemma}[Common-Denominator Recovery]\label{lem:denominator}
Conditioned on $A$ preserving all local row modules $\cM_\ell$, the least common multiple $\Delta'$ recovered from the $m_s$ random subset sums divides the true common denominator $\Delta$ and satisfies $\Pr(\Delta' \ne \Delta) \le 1/q$. On the event $\Delta' = \Delta$ (where $\gcd(\Delta, L) = 1$), Pass~2 outputs the exact centered integers $\Delta b_i \bmod L$ using $\tO(q^2)$ matrix-vector multiplications.
\end{lemma}

\begin{proof}
Every subset sum has reduced denominator dividing $\Delta$, so $\Delta' \mid \Delta$. Conversely, for each maximal prime power $\pi_0^u \parallel \Delta$, at least one integer $\Delta b_{i_*}$ is not divisible by $\pi_0$; conditioning on all memberships in $I \setminus \{i_*\}$, at most one of the two choices for $i_*$ makes $\pi_0$ divide the subset sum of $\Delta b_i$. Hence each subset misses $\pi_0^u$ with probability at most $1/2$, and a union bound across at most $\log_2\cB$ prime-power divisors of $\Delta$ gives
\[
\Pr(\Delta' \ne \Delta) \le (\log_2\cB) 2^{-m_s} \le \frac{1}{q}.
\]
Since $|\Delta b_i| \le \cB < P_0 / 2$, centered reduction in Pass~2 recovers $\Delta b_i$ exactly.
\end{proof}

\subsection{Linear-Space Kummer Interpolation and Total Complexity Budget}\label{sec:interpolation}

Once the certified table $(\beta_z)_{z \in \Omega_*}$ is obtained, \cite[Eq.~(3.11)]{liu} reduces recovering the discrete logarithm modulo $L$ to two rounds of affine linear systems $F_0 x = b$ over $J = \F_{q^d}$ with $O(q)$ rows and $m_{\mathrm{col}} = O(q)$ columns (including $D(0) = 1$ and degree cap $\deg D \le D_{\mathrm{cap}}$). Storing $F_0$ densely would require $O(q^2 d \log q)$ bits, exceeding $n^{4 + o(1)}$ by a factor of $d = \Theta(n)$; instead, we test consistency and solve $F_0 x = b$ using matrix-vector products only, storing $O(q)$ elements of $J$.

\runin{Random diagonal preconditioning}
Independently sample random diagonal matrices $D_1, D_2$ acting on the columns and rows of $F_0$, with diagonal entries drawn uniformly from a fixed subset of $J^\times$ of size $2^{\lfloor \log_2(q^4) \rfloor}$, and set
\[
T = D_1 F_0\trans D_2 F_0, \qquad v_{\mathrm{rhs}} = D_1 F_0\trans D_2 b, \qquad U_{\mathrm{im}} = \im(D_1 F_0\trans).
\]
If $\rk_J(F_0) = r > 0$, Cauchy--Binet expresses the sum of all $r \times r$ principal minors of $T$ as
\[
\sum_{|S| = |I'| = r} \bigl(\det F_0[I', S]\bigr)^2 \prod_{j \in S} (D_1)_{jj} \prod_{i \in I'} (D_2)_{ii},
\]
which contains distinct multilinear monomials and at least one nonzero square term. Hence, outside probability $O(q^{-3})$, the degree-$(m_{\mathrm{col}} - r)$ coefficient of the characteristic polynomial of $T$ is nonzero, making $T|_{U_{\mathrm{im}}}$ invertible so that solving $Tx = v_{\mathrm{rhs}}$ in $U_{\mathrm{im}}$ solves $F_0 x = b$ whenever $F_0 x = b$ is consistent.

\runin{Wiedemann scalar recurrence and two-round binary search}
If $v_{\mathrm{rhs}} = 0$, verify $x = 0$ directly. Otherwise, sample a random row vector $l$ over $J$, compute $s_i = l T^i v_{\mathrm{rhs}}$ for $0 \le i < 2m_{\mathrm{col}}$, and form
\[
S(X) = \sum_{i=0}^{2m_{\mathrm{col}} - 1} s_i X^i \in J[X].
\]
Run the extended Euclidean algorithm on $X^{2m_{\mathrm{col}}}$ and $S(X)$, stopping at the first remainder $N_1$ of degree $< m_{\mathrm{col}}$ with multiplier $D_3$. Because the generating-function denominator of the infinite sequence is $X^h f_*(1/X)$ (where $f_*$ is the minimal monic annihilating polynomial of $\{T^i v_{\mathrm{rhs}}\}$ of degree $h \le m_{\mathrm{col}}$), its cross-product with $N_1 / D_3$ has degree $< 2m_{\mathrm{col}}$ and is divisible by $X^{2m_{\mathrm{col}}}$, recovering $f_*(t) = t G(t) + a_0$ outside probability $O(q^{-3})$ and yielding candidate solution
\[
x = -a_0^{-1} G(T) v_{\mathrm{rhs}},
\]
which is checked row by row against $F_0 x = b$.

Each solve uses $O(q^3)$ operations in $J$ and stores $O(q)$ elements of $J$. Round~1 finds any valid solution at degree bound $r_0 d s$, and Round~2 binary-searches the minimal feasible cap on $\deg D$ across $O(\log q)$ steps. Even if a false rejection shifts the binary search, the final step recomputes all Kummer sample equations on $X_w \in [0, N)$ and checks $(N/L) \mid X_w$ (repeating on failure); by the uniqueness in~\cite[Theorem 3.1]{liu}, every accepted exponent is unconditionally exact.

\runin{Total auxiliary bit and space budget}
Each element of $J = \F_{q^d}$ has $O(d \log q)$ bits, and naive polynomial arithmetic and extended Euclid over $J$ take $\tO(d^2)$ bit operations per field operation; hence Wiedemann interpolation uses $\tO(q^3 d^2) \subseteq \tO(q^4)$ bit time and $\tO(qd) \subseteq \tO(q^2)$ space. Trial division up to $q^3$ ($\tO(q^3 B)$ time), curve construction and Berlekamp field embedding~\cite{berlekamp} ($\tO(q^3 + n^7 + p n^5)$ time), and digit-by-digit Pohlig--Hellman with sorted length-$O(q^{3/2})$ baby-step giant-step intersection on prime powers dividing $S_0$ ($\tO(q^{3/2} B^3 + B^4)$ time and $\tO(q^{3/2} B)$ space) all remain within $q^{4 + o(1)}$ bit time and $q^{2 + o(1)}$ space.

\begin{theorem}[Implicit Las Vegas Algorithm for Fixed and Slowly Growing Odd Primes]\label{thm:implicit}
Under Assumption~\ref{ass:imported}, for every fixed odd prime $p \ge 3$---and more generally whenever $\log p = o(\log \log n)$---with the tower parameters of Section~\ref{sec:projection} ($q = n^{2 + o(1)}$), there is a uniform zero-error Las Vegas algorithm solving the discrete logarithm problem in $\F_{p^n}^\times$ in expected bit time
\[
q^{4 + o(1)} = n^{8 + o(1)} \qquad \text{and working space} \quad q^{2 + o(1)} = n^{4 + o(1)} \text{ bits}.
\]
\end{theorem}

\begin{proof}
Combine the rank-preserving projection blocks of Lemma~\ref{lem:projection}, exact summation and implicit multiplication of Lemmas~\ref{lem:exactsum}--\ref{lem:implicit-vec} ($q^{2 + o(1)}$ time and space per product), two-pass base-$p$ lifting and denominator recovery of Lemma~\ref{lem:denominator} ($\tO(q^2)$ products, totaling $q^{4 + o(1)}$ time and $q^{2 + o(1)}$ space), B\'ezout certification of Lemma~\ref{lem:verification}, and linear-space Wiedemann interpolation above. Section~\ref{sec:failure} shows that each round succeeds with probability at least $1/2$, so at most $2$ expected retries complete the computation with zero error.
\end{proof}

\section{Growing Characteristic and Grouped Compression}\label{sec:growth}

When the odd prime $p$ grows faster than $\exp(o(\log \log n))$, the tower parameter $b_0$ of Section~\ref{sec:projection} need no longer diverge to infinity. In this section, we enforce a minimum digit-grouping length $t \ge 2$ on $b_0$ so that $q = a^H$ remains $n^{2 + o(1)}$, while controlling the bounded-$b_0$ monomial and carry tables via Newton-basis extraction and batched rectangular matrix multiplication.

\subsection{Grouped Parameters, Subset Projections, and Rectangular Batching}\label{sec:grouped}

Fix an integer $t \ge 2$, retain $\ell_0 = \lceil \log_p(8\Delta_0 + 40)^2 \rceil$, and set
\[
b_0 = \max\bigl\{t, \lfloor (\log_p \ell_0)/3 \rfloor\bigr\}, \qquad a = p^{b_0}, \qquad H = 2\bigl\lceil \ell_0 / (2b_0) \bigr\rceil, \qquad q = a^H.
\]
Whenever $p \le (\log n)^{1/t + o(1)}$, we have $\ell_0 \to \infty$, $\lambda = b_0 H \sim \ell_0$, $\log \ell_0 \sim \log \log n$, $q = n^{2 + o(1)}$, and
\[
\ell_0^{2/9} \le a \le \ell_0^{1 + o(1)}, \qquad \frac{\log(2 + b_0)}{\log a} = o(1),
\]
where $a \ge \ell_0^{2/9}$ follows from $\log_p \ell_0 < 3(b_0 + 1)$ and $b_0 \ge 2$. Consequently, $a^6$ and $a^8$ supply sufficiently many distinct evaluation points for $O(H)$ polynomials.

\runin{Subset-orbit rank projection}
When $a \log H$ is no longer $o(\log q)$, put $u_q = \lceil \log_2 q \rceil$ and restrict the projection analysis of Lemma~\ref{lem:projection} to an $a_\circ$-element label subset $S \subseteq k_0$ of size
\[
a_\circ = \min\Bigl\{a, \bigl\lfloor u_q / \lceil \log_2 u_q \rceil^2 \bigr\rfloor\Bigr\},
\]
which satisfies $a_\circ \ge 3$, $a_\circ \log H = o(\log q)$, and $\log(a / a_\circ) = o(\log a)$. Retaining $N_X = a^j$, the subset sum-collapse estimate gives
\[
\frac{1}{a_\circ}\, \EE_{x \mid v \ne 0}\!\left[a_\circ r - \dim \sum_{t \in S} g_{tx} V\right] \le 10r \left(\frac{r}{N_X}\right)^{1/(a_\circ - 1)}.
\]
Because the actual projection still sums over the full line $k_0 \supseteq S$, the full span contains the subset span, giving for uniform $\mu \in k_0$:
\[
\EE\bigl[\dim(PV)\bigr] \ge \frac{a_\circ}{a}\, r \left(1 - 10\left(\frac{r}{N_X}\right)^{1/(a_\circ - 1)}\right).
\]

Choosing the least integer $d_* = 2H + o(H)$ with $a^{d_*} \ge c(240 H)^{a_\circ - 1}$, at most $6H$ projection steps retain expected dimension fraction at least
\[
\sigma_0 = \frac{3}{4}\left(\frac{a_\circ}{a}\right)^{6H} = q^{-o(1)}
\]
in each block. Superposing $\lceil 12 u_q / \sigma_0 \rceil = q^{o(1)}$ independent blocks multiplies the residual kernel expectation by at most $1 - \sigma_0$ per block, bounding the final nonzero-kernel probability at each prime by $c \exp(-12 u_q) \le 2 q^{-10}$.

\runin{Tight coordinate budgets without inverse variables}
To keep all coordinate dimensions bounded by $2H + o(H)$ when $b_0$ is bounded, we rewrite the exact sum of Section~\ref{sec:exactsum} as a finite signed sum of terms of the form~\eqref{eq:sum} without auxiliary field-inversion variables:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
\item Eliminating the $d_*$ linear address equations analytically on the $(4H + 2)$-coordinate flagged grid label leaves at most $2H + 1$ input, $d_* + 1$ output, and $4H + 2 - d_* = 2H + o(H)$ internal coordinates (and $2H + 1$, $2H + 1$, $0$ on the transfer matrix).
\item Expanding whole-field nonzero tests as $[f \ne 0] = 1 - [f = 0]$, taking conjugates of numerators and denominators on each chart, and clearing denominators yields $O(H)$ constant-degree equations over $k_0$ with zero added inverse variables.
\end{itemize}

\runin{Newton-basis internal monomial extraction and rectangular matrix batching}
In~\eqref{eq:indicator}, $r = O(b_0)$ and $s_0 = O(H)$ still give $\exp(O(H \log(2 + b_0))) = q^{o(1)}$ expanded products and $q^{o(1)}$ carry vectors. On the $d_t = 2H + o(H)$ internal coordinates, consider the downward-closed exponent set
\[
\cI = \bigl\{\beta \in \NN^{d_t} : \|\beta\|_1 \le D\bigr\}, \qquad N'_1 = |\cI| = \binom{D + d_t}{d_t} \le q^{2/b_0 + o(1)}.
\]
Taking a monic unramified polynomial extension of $S$ with residue field $\F_{a^8}$ and evaluating at distinct nodes, triangularity of the multivariate Newton basis expresses the $(x, y)$-polynomial coefficient of any single prescribed internal carry exponent as a fixed linear combination of these $N'_1$ evaluations (accumulated on the fly and discarded).

On the $d_x + d_y \le 4H + o(H)$ external variables, pack monomials of total degree $\le D$ into boxes indexed by $\lfloor \alpha / w \rfloor$ with $w = \max(1, \lceil D / H \rceil)$: there are at most $2^{5H + o(H)} = q^{o(1)}$ boxes, each requiring at most
\[
(2w)^{4H + o(H)} \le q^{4/b_0 + o(1)}
\]
slots, so precomputing all digit-transfer tables takes $q^{6/b_0 + o(1)}$ bit time and $q^{4/b_0 + o(1)}$ bits of space.

With carries and digit index $i$ fixed, the digit-transfer matrix has size at most $P \times P$ where $P = p^m = q^{2/b_0 + o(1)}$, acting on $P^{b_0 - 1}$ columns indexed by written output digits and unread input digits. Processing $P^{t - 1}$ columns per batch across $P^{b_0 - t}$ batches reduces each transposed batch to multiplying a $P^{t - 1} \times P$ matrix by a $P \times P$ matrix. By~\cite[Theorem 1.2]{amanov}, the rational rectangular matrix multiplication exponent is at most
\[
\frac{(2t - 1)^2}{4(t - 1)} = t + \frac{1}{4(t - 1)},
\]
so each implicit matrix-vector product with $A$ runs in bit time
\[
P^{b_0 + 1/[4(t - 1)] + o(1)} = q^{2 + 1/[2b_0(t - 1)] + o(1)}
\]
and working space $q^{2 + o(1)}$ bits.

\begin{theorem}[Digit-Grouped Compression for Growing Characteristics]\label{thm:grouped}
Under Assumption~\ref{ass:imported}, fix an integer $t \ge 2$. If the odd prime $p = p(n) \ge 3$ satisfies
\[
\limsup_{n \to \infty} \frac{\log p}{\log \log n} \le \frac{1}{t}
\]
(equivalently, $p \le (\log n)^{1/t + o(1)}$), then there is a uniform zero-error Las Vegas algorithm solving the discrete logarithm problem in $\F_{p^n}^\times$ in expected bit time and working space
\[
n^{8 + 1/[t(t - 1)] + o(1)}, \qquad n^{4 + o(1)} \text{ bits}.
\]
In particular, $t = 2$ yields expected bit time $n^{8.5 + o(1)}$, and $t = 3$ yields $n^{49/6 + o(1)}$.
\end{theorem}

\begin{proof}
Across $\tO(q^2)$ base-$p$ digit-lifting steps (with precomputation $q^{6/b_0 + o(1)} \le q^{3 + o(1)}$ for $b_0 \ge 2$), total expected bit time is
\[
q^{4 + 1/[2b_0(t - 1)] + o(1)}.
\]
Substituting $q = n^{2 + o(1)}$ and $b_0 \ge t$ yields $n^{8 + 1/[t(t - 1)] + o(1)}$ expected bit time and $q^{2 + o(1)} = n^{4 + o(1)}$ bits of working space.
\end{proof}

\subsection{The Polylogarithmic-Exponent Transition Regime}\label{sec:transition}

When $p \le (\log n)^{\delta + o(1)}$ for a larger exponent $\delta > 1/t$, put
\[
\eta = \max\!\left(0, 1 - \frac{1}{\delta t}\right).
\]
The evaluation nodes of exact summation remain sufficient, while the upper bound on $a$ becomes $\ell_0^{\max(1/3, \delta t) + o(1)}$ instead of $\ell_0^{1 + o(1)}$.

To keep the number of projection steps per block close to $H$ rather than $6H$, we shorten curve point labels. For any finite point $A_0 = (x_0, y_0)$, the horizontal coordinate $x_0 \in k$ determines $y_0$ up to sign $\pm y_0$. Expanding $y_0$ in a fixed basis of $k/k_0$, let $i_* \in [0, H)$ be the index of its first nonzero $k_0$-coordinate, and represent $A_0$ by the collision-free triple
\[
\bigl(x_0 \in k_0^H,\quad y_{0, i_*} \in k_0^\times,\quad \text{$5$-digit base-$a$ encoding of $i_*$}\bigr),
\]
which distinguishes $+y_0$ from $-y_0$ and, combined with $(D, E')$ and flags, gives total label dimension $j = 3H + 8$. Splitting the sum into $H$ charts by $i_*$ and eliminating the linear address equations keeps internal dimension $2H + o(H)$ while requiring at most $H + 8$ projections per block (retaining fraction $\frac{3}{4}(a_\circ / a)^{H + 8}$) and hence at most $q^{\eta + o(1)}$ blocks.

\begin{theorem}[Transition Regime Bounds]\label{thm:transition}
Under Assumption~\ref{ass:imported}, fix an integer $t \ge 2$ and real $\delta > 0$. Whenever $p \le (\log n)^{\delta + o(1)}$, there is a uniform zero-error Las Vegas algorithm solving the discrete logarithm problem in $\F_{p^n}^\times$ in expected bit time and working space
\[
n^{8 + 1/[t(t - 1)] + 2\eta + o(1)}, \qquad n^{4 + 2\eta + o(1)} \text{ bits}, \qquad \eta = \max\!\left(0, 1 - \frac{1}{\delta t}\right).
\]
For example, choosing $t = 2$ on $1/2 < \delta < 2/3$ gives time exponent $10.5 - 1/\delta < 9$ (and whenever this bound exceeds that of Theorem~\ref{thm:explicit}, one runs Theorem~\ref{thm:explicit} directly).
\end{theorem}

\subsection{Reusing Projection Space via Shared-Toeplitz Binary Trees}\label{sec:j7}

The extra $q^{\eta + o(1)} = n^{2\eta + o(1)}$ space factor in Theorem~\ref{thm:transition} comes from keeping digit-transfer tables for all $q^{\eta + o(1)}$ blocks simultaneously. Whenever $t \ge 3$ (so $b_0 \ge 3$), we eliminate this factor completely by combining blocks pairwise along a binary tree of depth $d_0 = O(\log q)$.

\runin{Layer-shared Toeplitz compression}
At each tree layer, pad every group to common height ($2c$ in internal layers) and left-multiply \emph{all} groups in that layer by the \emph{same} random $c \times 2c$ Toeplitz matrix, drawing independent Toeplitz parameters across different layers. Fixing local coordinates at a prime $\ell \mid L$ and conditioning on the layer inputs having full rank $c$, let $r_i \ge 0$ be the incremental quotient dimension of group $i$ modulo the row span of groups $1, \dots, i - 1$, so $\sum_i r_i = c$.

Applying Lemma~\ref{lem:toeplitz} to a full-column-rank $m_0 \times r_i$ basis of group $i$'s incremental quotient shows that its first $r_i$ compressed outputs fail to preserve rank $r_i$ with probability at most $r_i / Q_s$. Summing over all nonzero-rank groups bounds the entire layer's failure probability by
\[
\sum_i \frac{r_i}{Q_s} = \frac{c}{Q_s},
\]
and across $d_0 = O(\log q)$ layers and $\#\{\ell \mid L\} \le \sqrt{q}$ primes this adds at most $d_0 c \sqrt{q} / Q_s = o(1)$ to the round failure probability.

\runin{Depth-first on-demand leaf evaluation}
Stacking the final $c$ root rows with $B_0$ forms $K$, and we traverse the binary tree depth-first during each of the $\tO(c)$ base-$p$ digit-lifting steps (where tree multiplications enlarge intermediate integers to at most $O(\log^2 q)$ bits). Each active tree layer stores only one length-$c$ vector awaiting its sibling together with that layer's Toeplitz seed. Reconstructing each leaf transfer table on demand costs $q^{6/b_0 + o(1)} \le q^{2 + o(1)}$ bit time since $b_0 \ge 3$, and releasing each leaf immediately after multiplication bounds peak working space by $q^{2 + o(1)} = n^{4 + o(1)}$ bits.

\begin{theorem}[Space Saving in the Transition Regime]\label{thm:j7}
Under the hypotheses of Theorem~\ref{thm:transition}, whenever $t \ge 3$, the expected bit-time bound $n^{8 + 1/[t(t - 1)] + 2\eta + o(1)}$ is achieved within
\[
n^{4 + o(1)}
\]
bits of working space.
\end{theorem}

\section{Correctness, Failure Probability, and Asymptotic Comparison}\label{sec:analysis}

This section collects the per-step probabilistic error bounds from Sections~\ref{sec:relations}--\ref{sec:growth}, verifies the zero-error retry budget, and derives the expanded asymptotic crossover of Theorem~\ref{thm:explicit} against heuristic $L_Q[1/3, c']$ envelopes.

\subsection{Per-Round Failure Budget and Zero-Error Retries}\label{sec:failure}

When $L > 1$, Section~\ref{sec:notation} gives $d \ge 8$, $s \ge 16r_0 d + 40 \ge 168 > 136$, $q \ge 136^2$, $d \le \sqrt{q}/16$, $c \le 2q^2$, and $\#\{\ell \mid L\} \le \sqrt{q}$. Table~\ref{tab:failure} summarizes the failure probability upper bounds of all randomized subroutines within a single trial.

\begin{table}[htbp]
\centering
\caption{Upper bounds on per-round failure probabilities ($q \ge 136^2$, $c \le 2q^2$, $\#\{\ell \mid L\} \le \sqrt{q}$).}
\label{tab:failure}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\textwidth}{@{}Lll@{}}
\toprule
\textbf{Failure Event} & \textbf{Probability Bound} & \textbf{Reference} \\
\midrule
Bucket compression fails at one prime $\ell \mid L$ & $c^{-4} + 4/q$ & Lemma~\ref{lem:bucketing} \\
Implicit/grouped projection fails at one prime $\ell \mid L$ & $2q^{-10}$ & Lemma~\ref{lem:projection}, \S\ref{sec:grouped} \\
Toeplitz square compression fails at one prime $\ell \mid L$ & $4/q$ & Lemma~\ref{lem:toeplitz} \\
Common scalar is not a unit at one prime $\ell \mid L$ & $2/q^3$ & Lemma~\ref{lem:verification} \\
Common-denominator recovery $\Delta' \ne \Delta$ fails in a round & $1/q$ & Lemma~\ref{lem:denominator} \\
A solvable Kummer interpolation system is rejected & $6/q^2$ & Section~\ref{sec:interpolation} \\
\bottomrule
\end{tabularx}
\end{table}

In Table~\ref{tab:failure}, the first two rows are alternatives (explicit bucketing versus implicit/grouped projection). Every bound holds conditioned on previous steps succeeding with independent random coins, making no distributional assumption on the deterministic geometric matrix $H_0$. In the final row, the interpolation matrix $F_0$ has $m_{\mathrm{col}} \le 2r_0 d s + 2 < q$ columns, its principal-minor sum and Hankel determinants have degrees at most $2m_{\mathrm{col}}$ and $m_{\mathrm{col}}$, and at most $2(1 + O(\log q)) < q$ tests occur along the valid binary-search path.

Taking a union bound over all $\#\{\ell \mid L\} \le \sqrt{q}$ prime divisors of $L$, the total failure probability of one complete round under either explicit bucketing or implicit projection is at most
\[
\sqrt{q}\left(\frac{8}{q} + \frac{2}{q^3} + \frac{3}{q^8}\right) + \frac{1}{q} + \frac{6}{q^2} < \frac{1}{2}
\]
for sufficiently large parameters (and indeed for $q \ge 136^2$). Hence each independent round succeeds with probability at least $1/2$, requiring at most $2$ trials in expectation and multiplying all per-round bit-time bounds by at most a constant factor.

Every output is zero-error: Lemma~\ref{lem:verification} certifies the scaled logarithm table via group powering in $\F^\times$, and Section~\ref{sec:interpolation} checks $F_0 x = b$ row by row and verifies all Kummer sample equations for $X_w \in [0, N)$ before returning. Uniform labels are drawn by standard rejection sampling (fewer than $2$ draws on average); if strict termination on every infinite random tape is also desired, exhausting a fixed-length seed buffer after consecutive failures adds only $o(1/q)$ failure probability before deterministic fallback.

\subsection{Comparison with Subexponential Upper-Bound Envelopes}\label{sec:compare}

The comparison below concerns asymptotic upper-bound expressions rather than lower bounds on any algorithm. Using natural logarithms, put
\[
Q = p^n, \qquad y = \log p, \qquad \Phi(Q) = (\log Q)^{1/3}(\log \log Q)^{2/3},
\]
and write $E_9(p, n) = \exp((9 + o(1))\log(pn))$ for the expected bit-time envelope of Theorem~\ref{thm:explicit}.

\begin{theorem}[Comparison with $\exp((c' + o(1))\Phi(Q))$ Growth]\label{thm:crossover}
For odd primes $p = p(n) \ge 3$ as $n \to \infty$:
\begin{enumerate}[label=(\arabic*), leftmargin=2em,itemsep=2pt]
\item $\log E_9(p, n) = o(\Phi(Q))$ holds if and only if $y = o(\sqrt{n}\log n)$.
\item When $y \sim \kappa\sqrt{n}\log n$ ($\kappa > 0$),
\[
\frac{\log E_9(p, n)}{\Phi(Q)} \longrightarrow 9\kappa^{2/3}(2/3)^{2/3},
\]
which lies strictly below $c'$ whenever $\kappa < \frac{3}{2}(c'/9)^{3/2}$.
\item Writing $p = \exp((c'' + o(1))\Phi(Q))$ ($c'' > 0$) gives $\log E_9(p, n) / \Phi(Q) \to 9c''$, replacing the boundary condition $12c'' < c'$ of~\cite[Theorem 1.3]{liu} by $9c'' < c'$ (multiplying the comparable upper endpoint in $c''$ by $4/3$ and in $\kappa$ by $(4/3)^{3/2}$).
\end{enumerate}
\end{theorem}

\begin{proof}
As $n \to \infty$, $\log n = o(\Phi(Q))$, and the ratio satisfies
\[
\left(\frac{y}{\Phi(Q)}\right)^3 = \frac{y^2}{n(\log(ny))^2}.
\]
Thus $y = o(\sqrt{n}\log n)$ implies $\log E_9 = o(\Phi(Q))$; conversely, along any subsequence with $y \ge \varepsilon\sqrt{n}\log n$, monotonicity of $y \mapsto y / \log(ny)$ keeps $y / \Phi(Q)$ bounded strictly away from zero, proving~(1). Substituting $y \sim \kappa\sqrt{n}\log n$ gives $\log(ny) \sim \frac{3}{2}\log n$ and proves~(2), while $y = (c'' + o(1))\Phi(Q)$ yields $9c'' < c'$ and proves~(3).
\end{proof}

\section{Conclusion and Limitations}\label{sec:conclusion}

Under the imported prerequisites of~\cite{liu}, we have shown that the discrete logarithm and element-order problem in odd-characteristic finite fields $\F_{p^n}^\times$ admits zero-error Las Vegas algorithms with expected bit time $(pn)^{9 + o(1)}$ and working space $\tO(q^4)$ for arbitrary odd primes $p$ (or $\tO(q^5)$ time and $\tO(q^3)$ space without fast matrix multiplication), expected bit time $n^{8 + o(1)}$ and working space $n^{4 + o(1)}$ when $p$ is fixed or $\log p = o(\log \log n)$, and expected bit time $n^{8 + 1/[t(t - 1)] + o(1)}$ and working space $n^{4 + o(1)}$ when $p \le (\log n)^{1/t + o(1)}$ ($t \ge 2$), together with transition-regime bounds for $p \le (\log n)^{\delta + o(1)}$.

The scope of these results is subject to three limitations:
\begin{enumerate}[label=(\arabic*), leftmargin=2.2em,itemsep=2pt]
\item \textbf{Imported assumptions:} All complexity and correctness theorems assume Theorems~3.1 and 4.1 and the Section~5 identities of~\cite{liu} (both~\cite{liu} and \cite{zhang} are cited in their \texttt{v1} versions, and we have not re-proved all of their contents).
\item \textbf{Asymptotic upper bounds:} All time and space claims are asymptotic upper bounds and do not yield concrete runtime estimates at finite cryptographic sizes (finitely many small parameter pairs can be checked directly by enumeration).
\item \textbf{Target group:} The input group is the multiplicative group $\F_{p^n}^\times$ of a finite field; the auxiliary elliptic curve is used solely to generate algebraic relations, and no reduction to discrete logarithms in general elliptic-curve point groups is given.
\end{enumerate}

\section*{AI Disclosure}
Large language models were used throughout our process. The arithmetic input is due to the author. The manuscript and supplementary Lean checks are available at https://github.com/moutongxue/A-Probabilistic-Polynomial-Time-Algorithm-for-the-Discrete-Logarithm-Problem-in-Odd-Characteristi.

\end{document}